\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,graphicx,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Zel'dovich's (1970) Cosmic Pancakes Form Stably under Full Newtonian Gravity},
  pdfauthor={Dave Goel}
}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Open Question}

\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\sign}{\operatorname{sign}}

\title[Zel'dovich's pancakes under full Newtonian gravity]{Zel'dovich's (1970) Cosmic Pancakes Form Stably under Full Newtonian Gravity}
\author{Dave Goel}

\newcommand{\FigureFold}{%
\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{fig_fold.pdf}
  \caption{\textbf{A fold that closes.} An illustration: the shape of the fold and its mass are prescribed, and the force is computed from them. Here $t$ is the time that is left until the density becomes infinite. (a) to (c) Cut through a smooth fold without symmetry at three moments. Each line is a thin sheet of matter, and neighbouring lines differ by the same step of the label $q_1$. The particle (dot) and the marked sheet ($q_1=0.4$) keep their labels while the distance between them shrinks. (d) The density on the axis $x_2=x_3=0$ as a function of the label. Its peak grows from $3.3$ to $100$. (e) The pull along $x_1$ at the same points, from the full integral \eqref{eq:near} with the kernel $K_0$, settles: between $t=0.1$ and $t=0.01$ the highest density grows tenfold, the strongest pull by one seventh.}
  \label{fig:fold}
\end{figure}}

\newcommand{\FigureVoid}{%
\begin{figure}[t]
  \centering
  \includegraphics[width=0.72\textwidth]{fig_void.pdf}
  \caption{\textbf{The birth of a wall around a void.} A round void with the mean deficit $e(R)=\exp\bigl(1-1/(1-R^2)\bigr)$, balanced at $R=1$, without dark energy. Lengths are in units of the radius of the void. (a) Paths of shells in comoving distance. Matter from inside runs into the matter at the edge, and the first two shells meet at the dot. The line is the time from Corollary~\ref{cor:time}. (b) The density at five moments, as a function of the same distance.}
  \label{fig:void}
\end{figure}}

\newcommand{\FigureForce}{%
\begin{figure}[t]
  \centering
  \includegraphics[width=0.72\textwidth]{fig_force.pdf}
  \caption{\textbf{The density explodes, the force stays tame.} Largest derivative of the force near two prescribed folds, with respect to the label $q_1$ and the sideways position $y$, against the time $t$ that is left. For the smooth fold of Figure~\ref{fig:fold} it settles near $1$ while the highest density grows from $10$ to $10^5$. For sheets that are as rough as Theorem~\ref{thm:sheet} allows with $\alpha=\frac12$, here $x_1=tq_1+|y|^{3/2}$, it grows like $t^{-1/2}$ (dashed: a line of this slope). This is the rate of the first estimate in \eqref{eq:force} for $\alpha=\frac12$. It is approached slowly, with a correction of relative size $t^{1/2}\log(1/t)$. Each value is the largest over $22$ points for the smooth fold and $6$ points for the rough one.}
  \label{fig:force}
\end{figure}}

\newcommand{\TableFirst}{%
\begin{table}[t]
  \centering
  \begin{tabular}{lcccc}
    \toprule
    Mean deficit $e(R)$ & Formula & Slope & Shells only & First $R$ \\
    \midrule
    $\beta(R)=\exp\bigl(1-1/(1-R^2)\bigr)$ & 2.186538 & 2.186538 & 2.186538 & 0.8150 \\
    flat floor, steep wall: $\sigma(2R-1)$ & 1.191780 & 1.191780 & 1.191780 & 0.8148 \\
    deep core, $\frac1{10}\beta(R)+\frac9{10}\beta(2R)$ & 2.677537 & 2.677537 & 2.677540 & 0.4082 \\
    \bottomrule
  \end{tabular}
  \vspace{1.2ex}
  \caption{Growth factor at the first crossing in three balanced voids. Lengths are in units of the radius of the void. Here $\sigma(x)=\varphi(1-x)/(\varphi(x)+\varphi(1-x))$ with $\varphi(x)=e^{-1/x}$ for $x>0$ and $\varphi(x)=0$ for $x\le0$, so the second profile is $1$ up to $R=\frac12$, and $\beta(R)=0$ for $R\ge1$. ``Formula'' is Corollary~\ref{cor:time}. The next two columns integrate Newton's law for the shells from $D=10^{-7}$ and do not use the formula. ``Slope'' follows $\partial r/\partial R$ until it vanishes. ``Shells only'' takes $8000$ shells, uses no derivative, and stops when two neighbours change places. The last column is the label of the shell that crosses first.}
  \label{tab:first}
\end{table}}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25945499}{January 4, 2027, 08:27 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/DSPHS.BQBTL}{mathpreprints.org/DSPHS.BQBTL}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Galaxies lie along a web of sheets and filaments that spans the universe. Zel'dovich (1970) explained its origin with an approximation: cold matter that starts almost uniform does not collapse to points but first to thin sheets, his pancakes, where the density becomes infinite. The approximation has guided cosmology for half a century, and simulations support the picture, but it replaces the changing force of gravity by a guess. A different approximation even led to the conjecture that sheets are the exception and that matter almost always collapses to thin threads. With the true force, sheets had been derived only for special exact solutions and, to first order, near a plane wave. We prove that they form without symmetry, for cold dark matter in an expanding universe with periodic boundary conditions, described by the three-dimensional Vlasov--Poisson equations with their full gravity. Every smooth initial state without rotation evolves smoothly for as long as the density stays bounded, and without dark energy every smooth growing disturbance of the uniform state, however small, reaches infinite density in a finite time. We give a condition on the state at a single moment: once the matter is squeezed enough in one direction, is still being squeezed, and is not squeezed as much in the two others, while no distant parts of it are about to meet, the density becomes infinite within a time that we bound, and the matter is crushed there in exactly one direction. The highest density then grows like one over the time that is left. Such a collapse to a sheet is therefore stable: it survives every sufficiently small change of the initial state. The condition is reached from every small disturbance of two kinds of generic states that are deep enough to collapse: plane waves, and universes with any number of separate round voids, each balanced by the matter around it. For voids the first collapse is the birth of a wall. The motion after the first collapse is not treated.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/DSPHS.BQBTL}{mathpreprints.org/DSPHS.BQBTL} and \href{https://github.com/david44hello/paper_zeldovich_cosmic_pancakes/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-04, 08:27 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25945499}{Zenodo 25945499} $\cdot$ \href{https://github.com/david44hello/paper_zeldovich_cosmic_pancakes/tree/v1}{GitHub}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_zeldovich_cosmic_pancakes/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

\subsection{The question}

On the largest scales galaxies are arranged in a web. Thin walls and filaments surround vast regions that are almost empty, the cosmic voids. The matter that built this web was spread almost evenly in the early universe, and most of it is dark and cold: its particles had nearly no random motion and feel only gravity.

Zel'dovich~\cite{Zeldovich1970} explained in 1970 why such matter should not simply fall together into round lumps. He let every particle move along a straight line, in suitable units of length and time, with a velocity that is fixed by the initial state. Neighbouring particles then meet when the map from initial to present positions is squeezed to zero in some direction. Since it would be a coincidence if two directions closed at the same place and time, the first objects should be flat. He called them pancakes. The picture that grew out of this is reviewed in~\cite{ShandarinZeldovich1989}.

The argument is a statement about straight lines. Under the true force of gravity the particles do not move on straight lines, the force changes as the matter moves, and it has to be computed from a density that becomes infinite at just the moment of interest. Nothing in the approximation shows that the tidal force of the forming sheet leaves the other two directions open. This paper proves that it does, once one direction is nearly closed and still closing, the others are open, and no distant parts of the matter are about to meet.

\FigureFold

\subsection{What was known}

\emph{Without gravity.} In suitable variables Zel'dovich's approximation is the free motion of particles. Arnold, Shandarin and Zel'dovich~\cite{ArnoldShandarinZeldovich1982} showed that the pancake is a general feature of such motion and listed the singularities that occur in one and two dimensions, and Arnold~\cite{Arnold1986} studied them in three. Recently Chen, El-Katri and Huang~\cite{ChenElKatriHuang2026} determined the first singularities in three dimensions for an open dense set of smooth initial velocities, with rotation allowed, and continued the motion, for analytic data, as that of particles that stick together. This is the closest result to ours. Gravity is absent from all of these works.

\emph{With gravity, in special cases.} In one dimension the approximation is exact until particle paths cross, and Roytvarf~\cite{Roytvarf1994} studied the singularities that follow, for matter without an expanding background. For round distributions of cold matter Hellaby and Lake~\cite{HellabyLake1985} found, in general relativity, necessary and sufficient conditions for the crossing of shells. Without dark energy a shell follows the same equation in Newton's theory, and the conditions imply that every void that is balanced by the matter around it must come to a crossing. There are also exact solutions without any symmetry. In general relativity Szekeres found a class for dust, with shells that are round, flat or hyperbolic, and Hellaby and Krasi\'nski~\cite{HellabyKrasinski2002} determined when the round ones cross. In Newton's theory Buchert~\cite{Buchert1989} found a class in which the motion near each particle is one-dimensional.

\emph{With gravity, near a plane wave.} Rampf and Frisch~\cite{RampfFrisch2017} computed the time and place of the first crossing for flows that differ slightly from a plane wave, to first order in the difference.

\emph{With gravity, in general.} That dense matter must collapse is known. Bertschinger and Jain~\cite{BertschingerJain1994} showed for an expanding universe without dark energy that a growing element of matter that is denser than the mean collapses in a finite time, unless it meets other matter before. In mathematics our equations are known as the pressureless Euler--Poisson equations with attractive force. Without any symmetry Chae and Tadmor~\cite{ChaeTadmor2008} proved, for a background that does not expand, that a smooth solution breaks down in finite time if at some point the velocity has no rotation and converges fast enough. Cheng and Tadmor~\cite{ChengTadmor2009} sharpened the condition and showed that the density becomes infinite. For matter that stays in a bounded volume Yuen~\cite{Yuen2014} proved the breakdown of every motion without rotation, if the cosmological constant is small. These proofs follow the divergence of the velocity, along one particle or on average. So all these results show that matter is crushed, but not whether it is crushed to a sheet, to a filament or to a point.

That the answer is not obvious was shown by a debate in the 1990s. Bertschinger and Jain~\cite{BertschingerJain1994} followed the tidal force along single particles, under the additional assumption that it evolves locally, without an exchange between neighbours, and found that ``even if the initial collapse is nearly one-dimensional, nonlinear coupling between the tide and shear tends to drive the shape of the collapsing mass into a filament rather than a pancake.'' They noted that this need not hold without the assumption. Bruni, Matarrese and Pantano~\cite{BruniMatarresePantano1995}, with the same assumption in general relativity, conjectured that it describes the last stage of every collapse. Then pancakes would form only for a set of measure zero, and ``the fate of every collapsing element in a pressureless fluid should be a triaxial spindle singularity.'' Kofman and Pogosyan~\cite{KofmanPogosyan1995} stressed that the force is not local and argued for pancakes with Zel'dovich's approximation, and Hui and Bertschinger~\cite{HuiBertschinger1996} found pancakes again with a better local approximation. Simulations showed pancakes first~\cite{ShandarinEtAl1995}, and in a linear analysis small disturbances of a plane collapse died out~\cite{MutohHiraiMaeda1997}. An exact case is the uniform ellipsoid in empty space~\cite{LinMestelShu1965}: if it starts from rest and one axis is the shortest, this axis closes first, while a spheroid with two equal short axes closes to a thread. None of this is a proof for general matter. For Newton's gravity Theorems~\ref{thm:sheet} and~\ref{thm:examples} decide the question with the full force, in the cases that they cover: near a generic plane wave, and whenever one direction is nearly closed and still closing while the two others are open and no distant parts are about to meet, matter is crushed first to a pancake. This happens for an open set of initial states, not for a set of measure zero.

Buchert~\cite{Buchert1994} called the classification of the generic structures in self-gravitating motion an unsolved problem: ``There is no proof specifying that class of motions which develop Lagrangian singularities.'' Theorems~\ref{thm:sheet} and~\ref{thm:examples} give such a class of growing modes. It is stable under small changes, and its first singularity is a Lagrangian singularity at which exactly one direction is lost (Remark~\ref{rem:lagrangian}). Feldbrugge and others~\cite{FeldbruggeEtAl2018} classified the possible caustics in terms of the map from labels to positions. Which of them gravity produces from generic initial states remains open.

\emph{Perturbation theory and simulation.} Zheligovsky and Frisch~\cite{ZheligovskyFrisch2014}, and with dark energy Rampf, Villone and Frisch~\cite{RampfVilloneFrisch2015}, proved that the series in powers of time for the paths of the particles converge near the start, also for initial states of limited smoothness. The motion up to and beyond the first crossing has been studied in detail by series expansions and by simulations~\cite{SagaTaruyaColombi2018,RampfHahn2020,SagaColombiTaruya2023,SagaEtAl2025}.

Point singularities without symmetry are also known for gases with pressure~\cite{BuckmasterShkollerVicol2019}. There the initial state is already steep and the gas steepens by itself. Here the initial state is almost uniform, and gravity does all the work.

\subsection{Results in words}

We prove four things about cold matter under its own gravity in an expanding universe. As usual in cosmology, the universe is a periodic box.
\begin{enumerate}[leftmargin=1.8em]
  \item The usual initial states of cosmology, the growing modes, define exactly one motion, it depends smoothly on them, and it has no rotation (Theorem~\ref{thm:start}). Existence near the start was known~\cite{ZheligovskyFrisch2014,RampfVilloneFrisch2015}.
  \item This motion, like every other smooth motion without rotation, stays smooth for as long as the density stays bounded (Theorem~\ref{thm:smooth}). So the first thing that can go wrong is always an infinite density. Without dark energy every start that is not exactly uniform comes to this point (Corollary~\ref{cor:every}).
  \item If at some moment the matter is nearly closed in one direction and still closing, the other two directions are open, and no distant parts are about to meet, then the density becomes infinite within a bounded time, and the matter is crushed in exactly one direction (Theorem~\ref{thm:sheet}).
  \item Generic plane waves, and universes with any number of generic round balanced voids, reach such a moment if they are deep enough, and so does every growing mode close to them in the norm of $C^{1,\alpha}$, without any symmetry (Theorem~\ref{thm:examples}). For exactly round voids without dark energy the time follows from a known condition (Corollary~\ref{cor:time}).
\end{enumerate}

\subsection{What we do not prove}

We say nothing about the motion after the first crossing. Not all initial states form sheets first. An exactly round overdensity whose mean contrast falls outward collapses to a point at its centre (Remark~\ref{rem:round}). One may hope that generic states do, but we do not prove this: Theorem~\ref{thm:sheet} applies to a state once the condition is met, and we verify the condition for the two classes above and everything close to them. The constant that says how nearly closed the matter has to be exists, but we do not compute it. We do not determine how the density varies in space around the first singularity, nor whether it is reached at a single point.

\subsection{Idea of the proof}
\label{sec:idea}

Shortly before the collapse the matter is nearly closed in one direction. The danger is the force. Its derivatives contain the density, which is about to become infinite, so they might close the other two directions as well, or stop the collapse.

The way out is to see the matter as a stack of thin sheets, one for each label along the squeezed direction. (The label of a particle is its position in the uniform state.) A flat, uniform sheet pulls equally hard at every distance. So pressing such sheets together raises the density without limit, but as long as they keep their order it does not change their pull. Real sheets are curved and carry uneven mass. The main step, Proposition~\ref{prop:force}, bounds what this adds: if $t$ is the time that is left and $0<\alpha<1$ the H\"older exponent in Theorem~\ref{thm:sheet}, the derivatives of the force with respect to the labels grow at most like $t^{\alpha-1}$, and their H\"older seminorm at most like $1/t$, although the density itself grows like $1/t$. We call this the \emph{closing-book estimate}: the pages of a closing book come together, but their pull stays tame.

The equations of motion are of second order in time. One integration of $t^{\alpha-1}$ over the short time that is left gives something small, and so do two integrations of $1/t$. So the direction that is closing goes on closing at nearly the same speed, the two others stay open, and matter is crushed in exactly one direction (Section~\ref{sec:proofsheet}). The hypotheses are inequalities about the state at one moment, nearby states satisfy them with slightly worse constants, and therefore the collapse is stable. Generic plane waves and families of separate balanced voids, for which the motion is known exactly, satisfy them shortly before their first crossing, if they are deep enough to cross at all, and by continuity so does every growing mode close to them (Section~\ref{sec:examples}).

That a smooth motion without rotation stays smooth while the density is bounded (Theorem~\ref{thm:smooth}) needs one more idea, because one direction could be squeezed faster and faster while another one is stretched. We look back in time: if matter were being squeezed very fast now, it would have been spread out impossibly a moment ago (Section~\ref{sec:proofsmooth}). Without dark energy, and together with a known comparison with a round ball~\cite{BertschingerJain1994}, this gives the collapse of every smooth start that is not uniform (Corollary~\ref{cor:every}).

\section{Equations and theorems}
\label{sec:theorems}

\subsection{Equations}

We use comoving coordinates on the torus $\T^3=(\R/\mathbb Z)^3$. Distances between labels and between positions are distances on the torus. We label each particle by its position $q$ in the uniform state. Let $x(q,s)$ be its position at time $s$, with $x(q,s)-q$ periodic in $q$. Write
\begin{equation}
  F=\frac{\partial x}{\partial q},\qquad J=\det F .
\end{equation}
As long as $x(\cdot,s)$ is one to one, the density in units of its mean is $\rho(x(q,s),s)=1/J(q,s)$, and the Vlasov--Poisson equations for cold matter are
\begin{equation}
  \label{eq:motion}
  \ddot x + h(s)\,\dot x = -\nabla\phi(x,s),\qquad \Delta\phi = c(s)\,(\rho-1).
\end{equation}
The functions $h$ and $c>0$ are smooth for $s>0$ and contain the expansion of the universe. Without dark energy we take for $s$ the growth factor $D$, and then
\begin{equation}
  \label{eq:eds}
  h=\frac{3}{2D},\qquad c=\frac{3}{2D^2}.
\end{equation}
With dark energy, in the form of a cosmological constant in a flat universe, we take the scale factor. Then $h$ and $c$ are given in \eqref{eq:hc}, and they differ from \eqref{eq:eds} by factors $1+O(s^3)$. Theorems~\ref{thm:start} to~\ref{thm:examples} hold in both cases.

Throughout, $0<\alpha<1$ is fixed and $|f|_\alpha$ is the H\"older seminorm.

\subsection{Theorems}

\begin{theorem}[The start]
\label{thm:start}
Let $\psi_1\in C^{1,\alpha}(\T^3;\R^3)$ be the gradient of a periodic function. There is exactly one solution $x=q+\Psi$ of \eqref{eq:motion} near $s=0$ with $\Psi=O(s)$ in $C^{1,\alpha}$ and $\Psi/s\to\psi_1$. At each later time at which it exists with $J>0$, the state $(x,\dot x)$ is a smooth function of $\psi_1$ in the norm of $C^{1,\alpha}$. If $\psi_1$ is smooth, then the solution is smooth in $(q,s)$ for $s>0$. Its velocity as a function of $x$ has no rotation for as long as the solution exists with $J>0$.
\end{theorem}

We call this solution the \emph{growing mode} of $\psi_1$.

\begin{theorem}[Smooth while the density is finite]
\label{thm:smooth}
Let $0<s_0<S<\infty$, and let $x$ be a smooth solution of \eqref{eq:motion} on $[s_0,S)$ with $J>0$, whose velocity as a function of $x$ has no rotation at the time $s_0$. If the density is bounded on $[s_0,S)$, the solution continues smoothly beyond $S$. In particular this holds for the growing mode of every smooth $\psi_1$.
\end{theorem}

\begin{theorem}[Collapse to a sheet]
\label{thm:sheet}
Let $x$ be a solution of \eqref{eq:motion} of class $C^{1,\alpha}$ with $J>0$ at a time $T_1>0$. Let $M,b,\ell_0,v_0,d_0,r_0$ be positive numbers, with $r_0$ small depending on $M$, $b$, $\ell_0$ and $\alpha$, such that at time $T_1$:
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=3.2em]
  \item $\sup|F|+|F|_\alpha+\sup|\dot F|+|\dot F|_\alpha\le M$;
  \item at each label with $J\le \ell_0$ we have, in suitable orthonormal axes for $x$ and for $q$, both positively oriented,
    \[ \det\frac{\partial(x_2,x_3)}{\partial(q_2,q_3)}\ \ge\ b ; \]
  \item $\dot J\le -v_0$ where $J\le \ell_0$;
  \item $|x(q)-x(q')|\ge d_0$ whenever $|q-q'|\ge r_0$.
\end{enumerate}
There is a number $k_0>0$, which depends only on these constants, on $\alpha$ and on bounds for $h$ and $c$ on $[T_1,T_1+1]$, with the following property. If $j=\min J(\cdot,T_1)\le k_0v_0$, then there is a time $T\le T_1+2j/v_0$ such that
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.4em]
  \item the solution stays in $C^{1,\alpha}$ with $J>0$ before $T$, and $F$ and $\dot F$ extend continuously to $s=T$;
  \item the set $Z$ of labels with $J(\cdot,T)=0$ is not empty, and $\rank F(q,T)=2$ for every $q\in Z$;
  \item $(T-s)\,\max\rho(\cdot,s)\to 1/\min_{Z}|\dot J(\cdot,T)|$ as $s\to T$;
  \item the collapse is stable: every solution whose state $(x,\dot x)$ at the time $T_1$ is sufficiently close to the given one in $C^{1,\alpha}$ has the properties (a) to (c) too, with its own time $\tilde T\le T_1+5j/v_0$ and its own set $\tilde Z$.
\end{enumerate}
\end{theorem}

In words, (H2) says that only one direction is nearly closed, (H3) that it is still closing, and (H4) that no distant parts of the matter are about to meet. Statement (b) says that matter is crushed in exactly one direction: a small ball of matter around a label of $Z$ is flattened to a sheet, not to a filament and not to a point. The set $Z$ itself may be as small as a single label at the time $T$. How small $r_0$ has to be is said in Section~\ref{sec:charts}. If the solution in the theorem is a growing mode, then by Theorem~\ref{thm:start} its state at the time $T_1$ depends continuously on $\psi_1$. So its collapse to a sheet also survives every sufficiently small change of $\psi_1$ in $C^{1,\alpha}$ for which $\psi_1$ remains a gradient.

For the examples we need two families of initial fields.

\emph{Plane waves.} $\psi_1(q)=-(p(q_1),0,0)$ with $p$ smooth and periodic, with mean zero, and not zero everywhere.

\emph{Separate balanced voids.} Let $B_1,\dots,B_N$ be balls in $\T^3$ with centres $c_i$, radii $R_i\le\frac12$ and disjoint interiors, and
\begin{equation}
  \label{eq:voids}
  \psi_1(q)=\tfrac13\,e_i(|q-c_i|)\,(q-c_i)\quad\text{in } B_i,\qquad \psi_1=0\ \text{ outside all balls.}
\end{equation}
Here $e_i(R)$ is the mean deficit of density inside the radius $R$, to first order and at $s=1$. We assume that $\psi_1$ is smooth and $e_i>0$ on $[0,R_i)$. That $e_i$ vanishes at $R_i$ means that the void is balanced by the matter around it within a finite distance. In a universe without dark energy every such void comes to a crossing~\cite{HellabyLake1985}. With dark energy the growth comes to an end, and shallow disturbances never cross~\cite{BrauerRendallReula1994}. The \emph{first crossing} is the first time at which $J$ vanishes at some label. We call a family of voids, or a plane wave, \emph{deep enough} if it takes place at a finite time.

We call a plane wave or a family of voids \emph{generic} if at the first crossing no whole interval of planes $q_1=\mathrm{const}$ or shells $|q-c_i|=R$ closes at the same instant, that is, $J$ does not vanish on a whole interval of them. The profiles that are excluded are contained in a closed set without interior (Proposition~\ref{prop:generic}).

\begin{theorem}[Plane waves and voids]
\label{thm:examples}
Let $\psi_1$ be a generic plane wave or a generic family of separate balanced voids, deep enough if there is dark energy. Then there is $\varepsilon>0$ such that for every gradient $\tilde\psi_1$ of a periodic function with $\|\tilde\psi_1-\psi_1\|_{C^{1,\alpha}}<\varepsilon$ the growing mode of $\tilde\psi_1$ satisfies all hypotheses of Theorem~\textup{\ref{thm:sheet}}, including $j\le k_0v_0$, at some time. So its density becomes infinite at a finite time, and $\rank F=2$ at every label at which $J$ vanishes at this time: matter is crushed there in exactly one direction.
\end{theorem}

No symmetry is asked of $\tilde\psi_1$.

\begin{corollary}[The time of the first wall]
\label{cor:time}
Without dark energy, let $\psi_1$ be a family of separate balanced voids and $\nu_i(R)=-R\,e_i'(R)/e_i(R)$. Define a function $H$ of $w>0$ through a parameter $\theta>0$ by
\begin{equation}
  w=\frac{3}{20}\bigl(6(\sinh\theta-\theta)\bigr)^{2/3},\qquad
  H(w)=\frac32\,\frac{\sinh\theta\,(\sinh\theta-\theta)}{(\cosh\theta-1)^2}-1 .
\end{equation}
Then $H$ increases from $0$ to $\tfrac12$, and the first crossing takes place at the growth factor
\begin{equation}
  D_c=\min_i\ \min_{0<R<R_i,\ \nu_i(R)>2}\ \frac{H^{-1}\bigl(1/\nu_i(R)\bigr)}{e_i(R)} .
\end{equation}
It is never at the centre of a void.
\end{corollary}

The solution with $\sinh\theta$ is classical, and the condition $H=1/\nu$ for the crossing of neighbouring shells is equation~(2.5) of Blumenthal and others~\cite{BlumenthalEtAl1992}. It also follows from equation~(2.26) of Hellaby and Lake~\cite{HellabyLake1985}. What we add is that the smallest of these times is the time of the first singularity of the whole solution, for any number of voids, and with Theorem~\ref{thm:examples} that matter is crushed there to a sheet, for generic profiles also after every small change of the initial state.

The last statement is about all growing modes. Brauer, Rendall and Reula~\cite{BrauerRendallReula1994} gave examples of matter that is as close to uniform as one likes and still breaks down in a finite time without dark energy. In fact this happens always. The bound for the time is known, see Section~\ref{sec:every}. It says when matter is crushed at the latest, not how.

\begin{corollary}[Every start collapses]
\label{cor:every}
Let $\psi_1\ne0$ be smooth and the gradient of a periodic function, and let $a=\max(-\operatorname{div}\psi_1)$. This is the largest density contrast, to first order and at $s=1$, and $a>0$. Without dark energy the growing mode of $\psi_1$ is smooth with $J>0$ exactly up to a growth factor
\begin{equation}
  \label{eq:every}
  D_*\le\frac{3}{20}\,(12\pi)^{2/3}\,\frac1a=\frac{1.686\dots}a,
\end{equation}
and the density is unbounded as $D\to D_*$.
\end{corollary}

\section{Why the pull of a closing sheet stays tame}
\label{sec:mechanism}

The density becomes infinite, and the second derivatives of the potential contain the density. Why do they not tear the other two directions apart? The reason fits into a few lines.

Near the place of the collapse, cut the matter into thin sheets, one for each label $q_1$ along the squeezed direction. Use the label $q_1$ and the actual sideways position $y=(x_2,x_3)$ as coordinates, and write $x_1=X(q_1,y)$. Seen from close by, the sheet with label $q_1'$ is a flat plate with slope $B=\nabla_yX$ and with mass $m\dd q_1'$ for each unit of sideways area. A uniform plate pulls equally hard at every distance, along its normal:
\begin{equation}
  \text{pull of one plate}=-\frac c2\,\sign(q_1-q_1')\;m\,\frac{(1,-B)}{1+|B|^2}\dd q_1' .
\end{equation}
Until the first crossing the plates keep their order, so the sign depends on the labels alone. The sum is
\begin{equation}
  \label{eq:plates}
  -\nabla\phi=-\frac c2\int \sign(q_1-q_1')\;m(q_1',y)\,\frac{(1,-B(q_1',y))}{1+|B(q_1',y)|^2}\dd q_1'\;+\;\text{rest},
\end{equation}
and \emph{the distance between the plates, and with it the density, does not appear}. Pressing plates together raises the density without limit, but it does not change their pull. Figure~\ref{fig:fold} shows this for a prescribed fold, with the pull from the full integral. Saga, Colombi and Taruya~\cite{SagaColombiTaruya2023} used the same picture just after the crossing: for a pancake with three planes of symmetry they neglect the variation along the sheet, obtain a pull across it that is given by the labels and not by the density, and compare it with simulations. What has to be proved is that the neglected part stays harmless up to the crossing, without symmetry.

The rest comes from the curvature of the sheets and from mass that is spread unevenly along them. The work in Section~\ref{sec:proofsheet} is to show that it stays small enough. Its derivatives with respect to the labels may grow, but more slowly than the density, and one integration in time makes them harmless. The differences of these derivatives between neighbouring labels may grow as fast as the density, and there two integrations are enough. Figure~\ref{fig:force} shows the size of the derivatives near two prescribed folds.

\FigureForce

\section{The force as a function of the labels}
\label{sec:local}

This section collects what is standard: the force in terms of labels, local existence, and smoothness. We give the proofs because they are short in this form.

\paragraph{Conventions.}
$\|f\|_{1,\alpha}=\sup|f|+\sup|\partial f|+|\partial f|_\alpha$. Let $\Gamma$ be the periodic function with mean zero and $\Delta\Gamma=\delta-1$, and $K=-\nabla\Gamma$. Then $K$ is smooth away from $0$, and near $0$
\begin{equation}
  \label{eq:kernel}
  K=K_0+\text{smooth},\qquad K_0(z)=-\frac{z}{4\pi|z|^3}=-\nabla\Gamma_0(z),\qquad \Gamma_0(z)=-\frac1{4\pi|z|}.
\end{equation}
Since $\rho\dd x'=\dd q'$ for $x'=x(q')$, the force in \eqref{eq:motion} is $-\nabla\phi(x(q,s),s)=c(s)\,G[\Psi(\cdot,s)](q)$ with
\begin{equation}
  \label{eq:G}
  G[\Psi](q)=\int_{\T^3}K\bigl(x(q)-x(q')\bigr)\dd q',\qquad x(q)=q+\Psi(q),
\end{equation}
and the equations of motion become
\begin{equation}
  \label{eq:ode}
  \ddot\Psi+h(s)\dot\Psi=c(s)\,G[\Psi].
\end{equation}
The density has disappeared from the equation. We also write $E(x)=-\nabla\phi/c$ for the force at the position $x$, so that $G[\Psi](q)=E(x(q))$ and
\begin{equation}
  \label{eq:divcurl}
  \operatorname{div}E=1-\rho,\qquad \operatorname{curl}E=0 .
\end{equation}

Let $U$ be the set of all $\Psi\in C^{1,\alpha}(\T^3;\R^3)$ with $J>0$ everywhere. For $\Psi\in U$ the map $x$ is a local diffeomorphism of $\T^3$, so it is a covering, and since it can be deformed into the identity it has one sheet. Hence $x$ is one to one, and
\[
  \kappa(\Psi)=\inf_{q\ne q'}\frac{|x(q)-x(q')|}{|q-q'|}>0 .
\]
Since $|\kappa(\Psi)-\kappa(\Phi)|\le\sup|\partial\Psi-\partial\Phi|$, the set $U$ is open. Put $U_{\kappa,R}=\{\Psi\in U:\kappa(\Psi)\ge\kappa,\ \|\Psi\|_{1,\alpha}\le R\}$.

\begin{lemma}[The force map]
\label{lem:G}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
  \item $G$ is a $C^\infty$ map from $U$ to $C^{1,\alpha}$, and $G$ and each of its derivatives are bounded on each $U_{\kappa,R}$.
  \item $dG[0]=\Pi:=\nabla\Delta^{-1}\operatorname{div}$, the projection onto gradients of periodic functions. In particular $\Pi$ is bounded on $C^{1,\alpha}$.
  \item Let $\eta$ be a smooth function on $\T^3$ and $V$ an open ball that contains its support, and let $|x(q)-x(q')|\ge\kappa|q-q'|$ for $q,q'\in V$. Then $\int K(x(q)-x(q'))\,\eta(q')\dd q'$ is bounded in $C^{1,\alpha}(V')$ for each ball $V'$ whose closure lies in $V$, by a constant that depends only on $\kappa$, on $\sup|F|$ and $|F|_\alpha$ in $V$, and on $\eta,V,V'$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1. Formal derivatives.} Write $K=\zeta K_0+K_b$ with $K_b\in C^\infty(\T^3)$ and a smooth cutoff $\zeta$, equal to $1$ for $|z|\le\frac18$ and $0$ for $|z|\ge\frac14$. The part with $K_b$ is clear, so we replace $K$ by $\zeta K_0$. For $\Phi_1,\dots,\Phi_j\in C^{1,\alpha}$ of norm one put $\delta\Phi_i=\Phi_i(q)-\Phi_i(q')$ and
\begin{equation}
  \label{eq:Gj}
  G_j(q)=\int\nabla^j(\zeta K_0)\bigl(x(q)-x(q')\bigr)[\delta\Phi_1,\dots,\delta\Phi_j]\dd q' .
\end{equation}
The integrand is at most $C|q-q'|^{-2-j}|q-q'|^j$, so the integral converges. We show that $\|G_j\|_{1,\alpha}\le C(\kappa,R,j)$ on $U_{\kappa,R}$. Then Taylor's formula for $\theta\mapsto\zeta K_0(z+\theta\,\delta\Phi)$ under the integral shows that $G_j$ is the $j$-th derivative of $G$, and (a) follows.

\emph{Step 2. First derivatives.} Put $q'=q+a$ in \eqref{eq:Gj}. Then only differences of functions depend on $q$, and a derivative of $G_j$ in $q$ is a finite sum of integrals of the form
\begin{equation}
  \label{eq:I}
  I(q)=\int\nabla^m(\zeta K_0)(z)\,[w_0,w_1,\dots,w_{m-1}]\dd q',\qquad z=x(q)-x(q'),\quad m\ge1,
\end{equation}
with one rough entry $w_0=f(q)-f(q')$, where $f$ is a first derivative of $x$ or of one $\Phi_i$, and smooth entries $w_i=\Phi_i(q)-\Phi_i(q')$. So $|w_0|\le C|q-q'|^\alpha$ and $|w_i|\le C|q-q'|$ for $i\ge1$. The integrand is at most $C|q-q'|^{\alpha-3}$. This justifies the differentiation and gives $\sup|I|\le C$.

\emph{Step 3. H\"older bound.} Let $r=|q_1-q_2|$ be small. We compare $I(q_1)$ and $I(q_2)$ \emph{with the source $q'$ held fixed}. Let $\Lambda$ be large, depending on $\kappa$ and $R$. The part $|q'-q_2|<\Lambda r$ contributes at most $Cr^\alpha$ to each. In the part $|q'-q_2|>\Lambda r$ the vectors $z$ and $w_i$, $i\ge1$, change by at most $Cr$, which costs at most
\[
  C\int_{|a|>\Lambda r}r\,|a|^{\alpha-4}\dd a\le Cr^\alpha .
\]
The rough entry changes by $\omega=f(q_1)-f(q_2)$, which satisfies $|\omega|\le Cr^\alpha$ and \emph{does not depend on $q'$}. It remains to bound \eqref{eq:I} at $q=q_2$ over $|q'-q_2|>\Lambda r$ with $w_0$ replaced by $\omega$. The part $|q'-q_2|>\delta$, with a small constant $\delta=\delta(\kappa,R)$, is at most $C|\omega|$. For $|q'-q_2|<\delta$ put $a=q_2-q'$ and replace $z$ by $F(q_2)a$ and $w_i$ by $L_ia$, $L_i=\partial\Phi_i(q_2)$. The error in the integrand is at most $C|\omega||a|^{\alpha-3}$, which can be summed. What is left is
\begin{equation}
  \label{eq:shell}
  \int_{\mathcal A}\nabla^mK_0(Fa)[\omega,L_1a,\dots,L_{m-1}a]\dd a
  =\frac{\partial^{m-1}}{\partial\epsilon_1\cdots\partial\epsilon_{m-1}}\bigg|_{\epsilon=0}\int_{\mathcal A}\nabla K_0\bigl((F+\textstyle\sum\epsilon_iL_i)a\bigr)[\omega]\dd a
\end{equation}
with the shell $\mathcal A=\{\Lambda r<|a|<\delta\}$ and $F=F(q_2)$. For every invertible matrix $A$ the function $\nabla K_0(Aa)[\omega]$ is the derivative of $a\mapsto K_0(Aa)$ in the fixed direction $A^{-1}\omega$. So its integral over the shell is a difference of two surface integrals, and these are equal because $K_0$ is homogeneous of degree $-2$. Hence \eqref{eq:shell} vanishes, and $|I(q_1)-I(q_2)|\le Cr^\alpha$. This proves (a).

\emph{Step 4. Parts \textup{(b)} and \textup{(c)}.} For smooth $\Phi$ the density that belongs to $\Psi=\epsilon\Phi$ is $1-\epsilon\operatorname{div}\Phi+O(\epsilon^2)$, so $G[\epsilon\Phi]=\epsilon\,\Pi\Phi+O(\epsilon^2)$. For general $\Phi\in C^{1,\alpha}$ approximate by smooth functions that are bounded in $C^{1,\alpha}$ and converge in $C^1$, and use \eqref{eq:Gj} with $j=1$. For (c) repeat steps 2 and 3 for $j=0$ with the additional factor $\eta(q')$. Only differences $x(q)-x(q')$ with $q,q'\in V$ occur, and they are at most $\sup|F|\,|q-q'|$, so the size of $x-q$ does not matter. The derivative of $\eta$ gives one more term, which is less singular, and in \eqref{eq:shell} the replacement of $\eta(q')$ by $\eta(q_2)$ gains a factor $|a|$.
\end{proof}

This is the classical method of particle trajectories~\cite{MajdaBertozzi2002}. For incompressible fluids it goes back to Lichtenstein~\cite{Lichtenstein1927}.

\begin{lemma}[Local solutions]
\label{lem:local}
Let $s_0>0$ and $(\Psi_0,\dot\Psi_0)\in U\times C^{1,\alpha}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
  \item There is exactly one solution of \eqref{eq:ode} with values in $U$ and these data at $s_0$, on a maximal interval $[s_0,S_*)$. For each $s<S_*$ the state $(\Psi,\dot\Psi)(s)$ is a $C^\infty$ function of the data near $(\Psi_0,\dot\Psi_0)$, in the norm of $C^{1,\alpha}$.
  \item If $S_*<\infty$, then there are no $\kappa,R>0$ with $\Psi(s)\in U_{\kappa,R}$ for all $s<S_*$.
  \item If the data are of class $C^\infty$, then the solution is of class $C^\infty$ on $\T^3\times[s_0,S_*)$.
  \item The field $w=\sum_k\nabla_q\dot x_k\times\nabla_qx_k$ obeys $\dot w=-h\,w$. Where $w=0$, the matrix $N=\dot FF^{-1}=\nabla_xv$ of the velocity field $v$ is symmetric.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:G} equation \eqref{eq:ode} is an ordinary differential equation in the Banach space $C^{1,\alpha}\times C^{1,\alpha}$ with a smooth right side on $U\times C^{1,\alpha}$. (b) If $\Psi(s)\in U_{\kappa,R}$ for all $s<S_*$, then $G[\Psi]$ is bounded in $C^{1,\alpha}$. So $\dot\Psi$ is bounded, $(\Psi,\dot\Psi)$ converges in $C^{1,\alpha}$ as $s\to S_*$, the limit of $\Psi$ lies in $U$, and the solution can be continued.

(c) A function $f$ on $\T^3$ is smooth if and only if $\tau\mapsto f(\cdot+\tau)$ is a smooth map from $\R^3$ to $C^{1,\alpha}$. The kernel in \eqref{eq:G} sees only differences of positions, so $G[\Psi(\cdot+\tau)]=G[\Psi](\cdot+\tau)$, and the solution for the shifted data is the shifted solution. By (a) it depends smoothly on $\tau$ for every $s<S_*$. Derivatives in $s$ follow from \eqref{eq:ode}.

(d) In $\dot w$ the terms $\nabla\dot x_k\times\nabla\dot x_k$ vanish. In the rest insert $\ddot x_k=-h\dot x_k+c\,E_k(x)$. The force contributes $c\sum_{k,l}\partial_lE_k\,\nabla x_l\times\nabla x_k=0$, because $\partial_lE_k$ is symmetric. In the same way $w=\sum_{l<k}(\partial_lv_k-\partial_kv_l)\nabla x_l\times\nabla x_k$, and the three cross products are linearly independent since $J>0$.
\end{proof}

\section{Collapse to a sheet: proof of Theorem~\ref{thm:sheet}}
\label{sec:proofsheet}

In this section $C$ and $c_0,c_1>0$ denote constants that depend only on $M,b,\ell_0,v_0,d_0,r_0,\alpha$ and on bounds for $h$ and $c$ on $[T_1,T_1+1]$. They may change from line to line. None of them depends on a common displacement or drift of all matter: (H1) bounds $F$ and $\dot F$ only, but \eqref{eq:G} contains only differences of positions. So at each time we may shift the origin in space, and in a chart around a label $q_0$ we take $x(q_0,s)=0$.

\subsection{Axes, charts, and the choice of \texorpdfstring{$r_0$}{r0}}
\label{sec:charts}

Let $q_0$ be a label with $J(q_0,T_1)\le\ell_0$, and let $\sigma_1\le\sigma_2\le\sigma_3$ be the singular values of $F(q_0,T_1)$. No $2\times2$ minor in orthonormal axes exceeds $\sigma_2\sigma_3$, so (H2) gives $\sigma_2\sigma_3\ge b$. We take as axes the singular vectors, $F\mathbf f_i=\sigma_i\mathbf e_i$, both bases positively oriented, which is possible since $J>0$. In these axes $F(q_0,T_1)$ is diagonal. At the time $s$ define near $q_0$
\begin{equation}
  \label{eq:chart}
  Z(q)=(l,y),\qquad l=\mathbf f_1\cdot q,\qquad y=(x_2,x_3)(q,s).
\end{equation}
At $s=T_1$ and $q=q_0$ its derivative is $\operatorname{diag}(1,\sigma_2,\sigma_3)$, with an inverse bounded by $C(M,b)$. For $\varrho>0$ let
\[
  Q(\varrho)=\{(l,y):|l-l_0|<\varrho,\ |y-y_0|<\varrho\},\qquad (l_0,y_0)=Z(q_0).
\]

By the inverse function theorem there are positive numbers $\epsilon_0$, $R_1$, $\varrho_0$, $r_0$, \emph{which depend only on $M,b,\ell_0,\alpha$}, such that the following holds at every time $s$ with
\begin{equation}
  \label{eq:close}
  \sup|F(\cdot,s)-F(\cdot,T_1)|\le\epsilon_0,\qquad |F(\cdot,s)|_\alpha\le2M+1 .
\end{equation}
Let $V$ be the ball $|q-q_0|<R_1$. Then $x(V)$ has diameter less than $\frac18$, and:
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
  \item If $J(q_0,T_1)\le\ell_0/2$, then $J(\cdot,T_1)\le\ell_0$ in $V$. The map $Z$ is one to one on $V$, $Z$ and its inverse are bounded in $C^{1,\alpha}$ by $C$, the minor $\det\partial Z$ is at least $b/2$, and $Q(3\varrho_0)\subset Z(V)$.
  \item If $J(q_0,T_1)\ge\ell_0/2$, then $|x(q)-x(q')|\ge c_0|q-q'|$ for $q,q'\in V$.
  \item $4r_0\le R_1$ and $2r_0\le\varrho_0$, and in case (i) $Z$ maps the ball $|q-q_0|\le r_0$ into $Q(\varrho_0/2)$.
\end{enumerate}
This is the meaning of ``$r_0$ small'' in Theorem~\ref{thm:sheet}: we assume (H4) with this $r_0$ or a smaller one. For part (d) we want some room. So we choose $r_0$, and later $k_0$, small enough to serve also for the constants $2M,b/2,\ell_0/2,v_0/2,d_0/2$, and in the end we divide $k_0$ by four.

\subsection{The continuity argument}
\label{sec:bootstrap}

Let $[T_1,T)$ be the largest interval, $T\le T_1+1$, on which the solution exists with values in $U$ and
\begin{enumerate}[label=\textup{(B\arabic*)},leftmargin=3.0em]
  \item \eqref{eq:close} holds;
  \item $\dot J\le-v_0/2$ at every label with $J(\cdot,T_1)\le\ell_0$;
  \item $|x(q,s)-x(q',s)|\ge d_0/2$ for $|q-q'|\ge r_0$.
\end{enumerate}
At $T_1$ all three hold with room to spare. Put $t=T-s$ and $k=T-T_1$. We take $k_0\le\min(\frac14,\ell_0/(2v_0))$. At a label where $J(\cdot,T_1)=j$ we have $0<J\le j-\frac{v_0}2(s-T_1)$, so
\begin{equation}
  \label{eq:k}
  k\le2j/v_0\le2k_0\le\tfrac12 .
\end{equation}
If $J(q,T_1)\le\ell_0$ and $s<s'<T$, then $J(q,s)\ge J(q,s')+\frac{v_0}2(s'-s)$. With $s'\to T$,
\begin{equation}
  \label{eq:Jlower}
  J(q,s)\ge\tfrac{v_0}2\,t\qquad\text{if }J(q,T_1)\le\ell_0 .
\end{equation}
This lower bound is all that we need to know about the shape of the fold. The heart of the proof is the following estimate.

\begin{proposition}[Closing-book estimate]
\label{prop:force}
For $s\in[T_1,T)$,
\begin{equation}
  \label{eq:force}
  \sup|\partial_qG|\le C\,t^{\alpha-1},\qquad |\partial_qG|_\alpha\le C\,t^{-1}.
\end{equation}
\end{proposition}

\subsection{Mixed coordinates}
\label{sec:mixed}

Fix $s\in[T_1,T)$ and a label $q_0$ with $J(q_0,T_1)\le\ell_0/2$. We use $u=(l,y)\in Q(3\varrho_0)$ from \eqref{eq:chart} as coordinates and write the position as $x(u)=(X(u),y)$. Let $1/m$ be the minor $\det\partial Z$. Then
\begin{equation}
  \label{eq:lambda}
  \dd q=m\dd u,\qquad \lambda:=\partial_lX=m\,J,\qquad c_0t\le\lambda\le C,
\end{equation}
by Cramer's rule and \eqref{eq:Jlower}. The function $X$ is bounded in $C^{1,\alpha}$, and $m$, $\lambda$ are bounded in $C^\alpha$. For two points $u=(l,y)$, $u'=(l',y')$ we have
\begin{equation}
  \label{eq:dist}
  |x(u)-x(u')|\ge c_0\bigl(t|l-l'|+|y-y'|\bigr).
\end{equation}
Indeed $|X(l,y)-X(l',y)|\ge c_0t|l-l'|$ by \eqref{eq:lambda}, and $X(l',y)$ differs from $X(l',y')$ by at most $C|y-y'|$.

Let $\eta$ be a smooth cutoff in $u'$, equal to $1$ on $Q(\varrho_0)$ and with support in $Q(2\varrho_0)$, and $\mu=\eta m$. We split $G=G_{\rm near}+G_{\rm far}$,
\begin{equation}
  \label{eq:near}
  G_{\rm near}(u)=\int K_0\bigl(x(u)-x(u')\bigr)\mu(u')\dd u',\qquad u\in Q(\varrho_0/2).
\end{equation}
The far part comes from $K-K_0$, which is smooth on the set of differences that occur, and from sources $q'$ with $\eta\ne1$. For the latter let $|q-q_0|\le r_0$. If $q'\notin V$ or $|l'-l_0|\ge\varrho_0$, then $|q-q'|\ge r_0$, and (B3) gives $|x(q)-x(q')|\ge d_0/2$. If $|y'-y_0|\ge\varrho_0$, then $|x(q)-x(q')|\ge|y-y'|\ge\varrho_0/2$. So $G_{\rm far}$ is a smooth function of the position $x(q)$ with bounded derivatives, and its first derivatives with respect to $u$ are bounded in $C^\alpha$ by $C$.

\subsection{The field of one sheet}
\label{sec:onesheet}

For fixed $l'$ the points $x(l',y')$ form the graph of $g=X(l',\cdot)$ over the disc $D_0=\{|y'-y_0|<3\varrho_0\}$.

\begin{lemma}
\label{lem:sheet}
Let $|\nabla g|+|\nabla g|_\alpha\le L$ on $D_0$, let $\xi=(\xi_1,y)$ with $|y-y_0|\le\varrho_0$, and let $\delta=|\xi_1-g(y)|\in(0,1]$ be the gap. Then, with $C=C(L,\varrho_0,\alpha)$ and with the argument $\xi-(g(y'),y')$ of $K_0$,
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
  \item $\bigl|\int_{D_0}\nabla K_0\dd y'\bigr|\le C\delta^{\alpha-1}$;
  \item $\bigl|\int_{D_0}\nabla^2K_0\dd y'\bigr|\le C\delta^{\alpha-2}$;
  \item $\bigl|\int_{D_0\setminus\omega}\nabla K_0\dd y'\bigr|\le C\bigl(R(\delta+R)^{-2}+(\delta+R)^{\alpha-1}\bigr)$ for every disc $\omega$ of radius $R\le\varrho_0$ whose centre has at most the distance $R/2$ from $y$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{A flat sheet.} Let first $g$ be affine with slope $\beta=(\beta_2,\beta_3)$. Let $f$ be $\Gamma_0$ or one of its derivatives, so $f$ is harmonic away from $0$, and put $\mathcal T_k=\partial_k+\beta_k\partial_1$ for $k=2,3$. Along the sheet $\mathcal T_kf$ is a derivative in the variable of integration:
\[
  \partial_{y'_k}\bigl[f(\xi-(g(y'),y'))\bigr]=-(\mathcal T_kf)(\xi-(g(y'),y')).
\]
Insert $\partial_k=\mathcal T_k-\beta_k\partial_1$ into $\Delta f=0$:
\[
  (1+|\beta|^2)\,\partial_1^2f=\sum_k\mathcal T_k\bigl(2\beta_k\partial_1f-\mathcal T_kf\bigr).
\]
With this, and again $\partial_k=\mathcal T_k-\beta_k\partial_1$, \emph{every} second derivative of $f$ is a sum of terms $\mathcal T_k(\cdot)$ of first derivatives of $f$. So its integral over a part of the sheet is an integral over the rim, of size $|\nabla f|$. On $\partial D_0$ this is at most $C$. On $\partial\omega$ it is at most $C(\delta+R)^{-2}$ for $f=\Gamma_0$, on a curve of length $2\pi R$. This proves (a), (b), (c) for flat sheets, without the terms that contain $\alpha$.

\emph{A curved sheet.} Compare $g$ with its tangent plane $\tilde g$ at $y$. With $n=|y'-y|$ we have $|g-\tilde g|\le Ln^{1+\alpha}$. All points $(\theta g+(1-\theta)\tilde g,y')$ with $0\le\theta\le1$ have at least the distance $c(\delta+n)$ from $\xi$, by the argument for \eqref{eq:dist}. So the change of the integral is at most
\[
  C\int n^{1+\alpha}(\delta+n)^{-4}\dd y'\le C\delta^{\alpha-1},\qquad
  C\int n^{1+\alpha}(\delta+n)^{-5}\dd y'\le C\delta^{\alpha-2}
\]
in (a) and (b), and in (c) the first integral over $n\ge R/2$ is at most $C(\delta+R)^{\alpha-1}$. Constants are absorbed since $\delta\le1$.
\end{proof}

For $u\in Q(\varrho_0/2)$ and $l'\ne l$ put $B(u,l')=\int_{D_0}\nabla K_0(x(u)-x(l',y'))\dd y'$. The gap is at least $c_0t|l-l'|$. So (a) gives
\begin{equation}
  \label{eq:B1}
  |B(u,l')|\le C\,(t|l-l'|)^{\alpha-1}.
\end{equation}
For two points $u_1,u_2$ at distance $r$,
\begin{equation}
  \label{eq:B2}
  |B(u_1,l')-B(u_2,l')|\le C\,r\,(t|l_1-l'|)^{\alpha-2}\qquad\text{if }r\le c_1t|l_1-l'| .
\end{equation}
To see this, move the field point from $x(u_1)$ to $x(u_2)$ along a segment. \emph{The sheet does not move.} The gap changes by at most $Cr$, so it stays at least half as large if $c_1$ is small, and (b) bounds the derivative along the segment.

\subsection{Sideways derivatives of the force}
\label{sec:sideways}

\paragraph{A formula.}
Let $k\in\{2,3\}$, and let $x_{,k}=\partial_{y_k}x(u)=(\partial_{y_k}X,\delta_{2k},\delta_{3k})$. Then, with the outer normal $\mathbf n$ of the disc $D_0$,
\begin{align}
  \label{eq:formula}
  \partial_{y_k}G_{\rm near}(u)&=\int\!\!\int_{D_0}\nabla K_0\bigl(x(u)-x(u')\bigr)\,W(u,u')\dd y'\dd l'\notag\\
    &\quad-\int\mu(l',y)\oint_{\partial D_0}K_0\bigl(x(u)-x(l',y')\bigr)\,\mathbf n_k\dd\sigma\dd l',\\
  \label{eq:W}
  W(u,u')&=\mu(u')\,x_{,k}(u)-\mu(l',y)\,x_{,k}(u').
\end{align}
To prove it, cut $K_0$ off smoothly at $|z|<\epsilon$. Then the derivative of $G_{\rm near}$ is the integral of $\nabla K_0\,x_{,k}(u)\,\mu(u')$. Since $\nabla K_0(x(u)-x(u'))\,x_{,k}(u')=-\partial_{y'_k}K_0(x(u)-x(u'))$, the integral of $\nabla K_0\,x_{,k}(u')\,\mu(l',y)$ over $D_0$ is a term on the rim, and we may subtract it. Now $|W|\le C|u-u'|^\alpha$, and by \eqref{eq:dist} we have $|x(u)-x(u')|\ge c_0t|u-u'|$. So for fixed $t>0$ the integrals converge absolutely, uniformly in $u$ and $\epsilon$, and we may let $\epsilon\to0$.

The last term in \eqref{eq:formula} is bounded in $C^\alpha$ by $C$, because the rim has at least the distance $2\varrho_0$ from $y$. We split the weight into its value opposite the field point and the rest:
\begin{equation}
  \label{eq:split}
  \begin{gathered}
  W=V+\widetilde W,\qquad V(u,l')=W(u,(l',y))=\mu(l',y)\bigl(x_{,k}(u)-x_{,k}(l',y)\bigr),\\
  |V|\le C,\qquad|\widetilde W|\le C|y-y'|^\alpha .
  \end{gathered}
\end{equation}

\paragraph{Size.}
Since $V$ does not depend on $y'$, \eqref{eq:B1} bounds its contribution by $C\int(t|l-l'|)^{\alpha-1}\dd l'\le Ct^{\alpha-1}$. The contribution of $\widetilde W$ is at most, with $n=|y-y'|$,
\[
  C\int\!\!\int n^\alpha(t|l-l'|+n)^{-3}\dd y'\dd l'\le C\int(t|l-l'|)^{\alpha-1}\dd l'\le Ct^{\alpha-1}.
\]
Together with the rim term and $G_{\rm far}$,
\begin{equation}
  \label{eq:sup}
  |\partial_{y_k}G|\le C\,t^{\alpha-1}\quad\text{on }Q(\varrho_0/2)\cap Z(\{|q-q_0|\le r_0\}).
\end{equation}

\paragraph{H\"older norm.}
Let $u_1,u_2\in Q(\varrho_0/2)$, $r=|u_1-u_2|$. If $r$ is larger than a constant, \eqref{eq:sup} is enough, so let $r$ be small. As before \emph{we hold the source point $u'$ fixed}. Write $n=|y'-y_1|$. The weights satisfy
\begin{equation}
  \label{eq:weights}
  \begin{gathered}
  |V(u_1,l')-V(u_2,l')|\le Cr^\alpha,\qquad
  \widetilde W(u_1,u')-\widetilde W(u_2,u')=\omega(l')+\varepsilon(u'),\\
  |\omega|\le Cr^\alpha,\qquad|\varepsilon|\le Cr^\alpha|y'-y_2|^\alpha .
  \end{gathered}
\end{equation}
The first is clear from \eqref{eq:split}. For the second let $\omega(l')$ be the value of the left side at $y'=y_2$. Since $\widetilde W(u_2,(l',y_2))=0$, it is $\widetilde W(u_1,(l',y_2))$, at most $C|y_1-y_2|^\alpha$. As a function of $y'$ the left side is a constant plus
\[
  \mu(u')\bigl(x_{,k}(u_1)-x_{,k}(u_2)\bigr)-x_{,k}(u')\bigl(\mu(l',y_1)-\mu(l',y_2)\bigr),
\]
and here both brackets are at most $Cr^\alpha$ and the factors in front are in $C^\alpha$.

\emph{Step 1, the part with $V$.} It is
\[
  \int B(u_1,l')\bigl(V(u_1,l')-V(u_2,l')\bigr)\dd l'+\int\bigl(B(u_1,l')-B(u_2,l')\bigr)V(u_2,l')\dd l'.
\]
The first integral is at most $Cr^\alpha t^{\alpha-1}$. In the second we use \eqref{eq:B1} where $t|l_1-l'|<r/c_1$ and \eqref{eq:B2} elsewhere:
\[
  C\int_{|a|<Cr/t}(t|a|)^{\alpha-1}\dd a+C\int_{|a|>r/(c_1t)}r\,(t|a|)^{\alpha-2}\dd a\le C\,r^\alpha/t .
\]

\emph{Step 2, the part with $\widetilde W$, near.} Let $C_1$ be a large constant. Where $n<C_1r$ we bound the contributions of $u_1$ and $u_2$ separately. Integrating first over $l'$ we get at most
\[
  C\int_{n<Cr}n^\alpha\,\frac1{t\,n^2}\dd y'\le C\,r^\alpha/t .
\]

\emph{Step 3, the part with $\widetilde W$, far.} Let $n>C_1r$. By \eqref{eq:dist} and the choice of $C_1$ the segment from $x(u_1)$ to $x(u_2)$ keeps at least the distance $c(t|l_1-l'|+n)$ from $x(u')$. So the change of the kernel contributes at most
\[
  C\int\!\!\int_{n>C_1r}r\,n^\alpha(t|l_1-l'|+n)^{-4}\dd y'\dd l'\le\frac{Cr}t\int_{n>C_1r}n^{\alpha-3}\dd y'\le C\,r^\alpha/t,
\]
because $\alpha<1$. The change of the weight is $\omega+\varepsilon$. The part with $\varepsilon$ contributes at most $Cr^\alpha t^{\alpha-1}$, as in the estimate of the size. The part with $\omega(l')$, which is constant on each sheet, is $\omega(l')$ times the integral of $\nabla K_0(x(u_2)-x(u'))$ over the sheet without a disc of radius $C_1r$. By Lemma~\ref{lem:sheet}(c) it contributes at most
\[
  Cr^\alpha\int\Bigl(\frac r{(t|l_2-l'|+r)^2}+(t|l_2-l'|)^{\alpha-1}\Bigr)\dd l'\le C\,r^\alpha/t .
\]
Together with the rim term in \eqref{eq:formula} and with $G_{\rm far}$, for $u_1,u_2$ in the set in \eqref{eq:sup},
\begin{equation}
  \label{eq:hoelder}
  |\partial_{y_k}G(u_1)-\partial_{y_k}G(u_2)|\le C\,|u_1-u_2|^\alpha/t .
\end{equation}

\subsection{The squeezed direction}
\label{sec:squeezed}

The derivative along $l$ needs no estimate of its own. It follows from \eqref{eq:divcurl}, where $E$ is of class $C^1$ for $t>0$ by Lemma~\ref{lem:G}. Let $\beta=\nabla_yX(u)$ and let $P_i=\partial_{x_1}E_i$ at $x(u)$. Since $x(u)=(X(u),y)$,
\[
  \partial_lG_i=\lambda P_i,\qquad \partial_{y_k}G_i=\partial_{x_k}E_i+\beta_kP_i .
\]
From $\operatorname{curl}E=0$ we get $P_k=\partial_{x_k}E_1=\partial_{y_k}G_1-\beta_kP_1$. Insert this into $P_1+\sum_k\partial_{x_k}E_k=1-1/J$, multiply by $\lambda$, and use $\lambda/J=m$:
\begin{equation}
  \label{eq:algebra}
  \partial_lG_1=\frac{\lambda-m+\lambda\sum_k\bigl(\beta_k\,\partial_{y_k}G_1-\partial_{y_k}G_k\bigr)}{1+|\beta|^2},\qquad
  \partial_lG_k=\lambda\,\partial_{y_k}G_1-\beta_k\,\partial_lG_1 .
\end{equation}
This is the only place where the density $1/J$ enters, and it enters only through the product $\lambda/J=m$, which stays bounded. The term $-m/(1+|\beta|^2)$ comes from the pull of the plates in Section~\ref{sec:mechanism}. All coefficients are bounded in $C^\alpha$, so \eqref{eq:sup} and \eqref{eq:hoelder} hold for $\partial_lG$ too.

\begin{proof}[Proof of Proposition~\textup{\ref{prop:force}}]
Let $q_1,q_2$ be two labels with $|q_1-q_2|\le r_0$, and take $q_0=q_1$.

If $J(q_0,T_1)\le\ell_0/2$, then \eqref{eq:sup}, \eqref{eq:hoelder} and \eqref{eq:algebra} hold in the chart around $q_0$. By the chain rule $\partial_qG=\partial_uG\,\partial Z$, where $\partial Z$ is bounded in $C^\alpha$. This gives \eqref{eq:force} for this pair.

If $J(q_0,T_1)\ge\ell_0/2$, let $\eta$ be a smooth cutoff on labels, equal to $1$ for $|q'-q_0|\le2r_0$ and with support in $V$. The part of $G$ with $\eta$ is bounded in $C^{1,\alpha}$ on the ball $|q-q_0|\le r_0$ by Lemma~\ref{lem:G}(c). In the other part $|q-q'|\ge r_0$, and (B3) makes the kernel smooth.

If $|q_1-q_2|\ge r_0$, the bound for the size implies the second one, since $t^{\alpha-1}\le1/t$.
\end{proof}

\subsection{End of the proof}
\label{sec:closing}

Differentiate \eqref{eq:ode} with respect to the labels: $\ddot F+h\dot F=c\,\partial_qG$. With the integrating factor $I(s)=\exp\int_{T_1}^sh$ this is $I\dot F(s)=\dot F(T_1)+\int_{T_1}^sI\,c\,\partial_qG\dd\sigma$. So (H1) and \eqref{eq:force} give
\[
  \sup|\dot F(s)-\dot F(T_1)|\le Ck+C\int_{T_1}^T(T-\sigma)^{\alpha-1}\dd\sigma\le Ck^\alpha,\qquad
  |\dot F(s)|_\alpha\le C+C\int_{T_1}^s\frac{\dd\sigma}{T-\sigma} .
\]
The last bound may grow like a logarithm, but its integral does not:
\[
  |F(s)-F(T_1)|_\alpha\le Ck+C\int_{T_1}^T\!\int_{T_1}^{s'}\frac{\dd\sigma}{T-\sigma}\dd s'=Ck+C\int_{T_1}^T\frac{T-\sigma}{T-\sigma}\dd\sigma\le Ck .
\]
Moreover $\sup|F(s)-F(T_1)|\le Ck$. Since $\dot J$ is a polynomial in $F$ and $\dot F$, it changes by at most $Ck^\alpha$. The differences $x(q)-x(q')$ change by at most $Ck$. By \eqref{eq:k}, $k\le2k_0$. So if $k_0$ is small enough, depending only on the constants listed in the theorem, then (B1), (B2), (B3) hold with room to spare on all of $[T_1,T)$.

\emph{The density becomes infinite at $T$.} The bound for $\partial_qG$ is integrable in time, so $F$ and $\dot F$ converge uniformly as $s\to T$. Suppose that $\min J(\cdot,T)>0$. Then the limit of $\Psi$ lies in $U$. Since $K$ is odd, the integral of $G[\Psi]$ over the torus is zero, so the mean of $\Psi$ stays bounded, and with $F$ also $\Psi$. Since $\kappa$ is continuous in the norm of $C^1$, and $|F|_\alpha$ is bounded, $\Psi(s)$ stays in some $U_{\kappa,R}$. By Lemma~\ref{lem:local}(b) the solution continues beyond $T$, and so do (B1) to (B3). This contradicts the choice of $T$. So $\min J(\cdot,T)=0$, and $T\le T_1+2j/v_0$ by \eqref{eq:k}. This proves (a).

\emph{Rank two.} Let $J(q,T)=0$. Then $J(q,T_1)\le Ck\le\ell_0/2$ for small $k_0$. In the axes of Section~\ref{sec:charts} for $q_0=q$ the minor of $F(q,T)$ is at least $b/2$, so the rank is at least two. It is not three. This proves (b).

\emph{The density in time.} Let $v(q)=-\dot J(q,T)$. By (B2), $v\ge v_0/2$ on $Z$. From $|\dot F(s)-\dot F(T)|\le Ct^\alpha$ we get, uniformly in $q$,
\begin{equation}
  \label{eq:Jexpansion}
  J(q,s)=J(q,T)+v(q)\,t+O(t^{1+\alpha}).
\end{equation}
At a point of $Z$ where $v$ is smallest this gives $\min J(\cdot,s)\le t\,(\min_Zv+O(t^\alpha))$. Conversely let $J(\cdot,s)$ be smallest at $q_s$. By \eqref{eq:Jexpansion} $J(q_s,T)\le Ct$, so $q_s$ approaches the compact set $Z$ as $s\to T$. Since $v$ is continuous and $J(\cdot,T)\ge0$, $\liminf t^{-1}J(q_s,s)\ge\min_Zv$. This proves (c).

\emph{Stability.} (H1) to (H4) are inequalities between continuous functions of the state at $T_1$ in $C^{1,\alpha}$. So every solution whose state is close enough satisfies them with $2M,b/2,\ell_0/2,v_0/2,d_0/2$, and its smallest $J$ at $T_1$ is at most $\frac54j$. Since $j\le k_0v_0$ and $k_0$ was divided by four, $\frac54j$ is small enough for these constants, and (a) to (c) hold with $\tilde T\le T_1+2\cdot\frac54j/(v_0/2)=T_1+5j/v_0$. This proves (d), and with it Theorem~\ref{thm:sheet}. \qed

\begin{remark}[The sheet in phase space]
\label{rem:lagrangian}
At the time $T$ only the picture in space is singular. The map $q\mapsto(x,\dot x)(q,T)$ into phase space is of class $C^1$ by part (a), and it is an immersion: let $F\xi=0$ with $\xi\ne0$ at a label of $Z$, and let $\mathbf e\ne0$ be orthogonal to the range of $F$. Since $F$ has rank two, $\dot J$ is a multiple of $\mathbf e\cdot\dot F\xi$, and $\dot J\ne0$ there, so $\dot F\xi\ne0$. If the velocity has no rotation, then $\sum_k\dd\dot x_k\wedge\dd x_k=0$ by Lemma~\ref{lem:local}(d), and by continuity also at $T$. So the matter fills an immersed Lagrangian submanifold of phase space, of dimension three, and the first singularity is one of its projection to space, with a kernel of dimension one. This is a Lagrangian singularity in the sense of Arnold~\cite{Arnold1972}. His list of generic normal forms needs more derivatives at the time $T$ than we have, so we do not claim one of them.
\end{remark}

\section{Smooth while the density is finite: proof of Theorem~\ref{thm:smooth}}
\label{sec:proofsmooth}

Let $\rho\le P$ on $[s_0,S)$. In this section $C$ depends on $P$, $S$, $s_0$ and on the smooth state at $s_0$. Let $v$ be the velocity as a function of $x$ and $N=\nabla_xv=\dot FF^{-1}$. Since $v$ has no rotation at $s_0$, the field $w$ of Lemma~\ref{lem:local}(d) vanishes there, and then it vanishes on all of $[s_0,S)$. So $N$ is symmetric. For a growing mode this holds with every $s_0\in(0,S)$ by Theorem~\ref{thm:start}. In terms of $x$ the equations are
\begin{equation}
  \label{eq:euler}
  \partial_sv+v\cdot\nabla v+hv=cE,\qquad \partial_s\rho+v\cdot\nabla\rho+\rho\operatorname{div}v=0 .
\end{equation}
For weak solutions of the Vlasov--Poisson equations with bounded density Loeper~\cite{Loeper2006} proved uniqueness. Here we need more, namely that a smooth solution stays smooth. The difficulty is that only the density is bounded. A priori one eigenvalue of $N$ could tend to $-\infty$ while another one tends to $+\infty$. Put
\[
  \mathcal X=\|v\|_{H^3}+\|\rho\|_{H^2},\qquad Y(s)=\log\bigl(e+\max_{[s_0,s]}\mathcal X\bigr).
\]

\emph{Step 1. Tidal force:} $c\sup|\nabla E|\le L$ with $L(s)=C(1+Y(s))$. We have
\[
  \partial_iE_j(x)=\lim_{\epsilon\to0}\int_{|x-x'|>\epsilon}\partial_iK_j(x-x')\bigl(\rho(x')-\rho(x)\bigr)\dd x'+O(P).
\]
For $f\in H^2(\T^3)$ the Cauchy--Schwarz inequality for Fourier series gives $|f(x)-f(x')|\le C\|f\|_{H^2}|x-x'|^{1/2}$, because $\sum_{\mathbf k\ne0}|\mathbf k|^{-4}\min(1,|\mathbf k|^2a^2)\le Ca$. So the part $|x-x'|<\delta$ of the integral is at most $C\|\rho\|_{H^2}\delta^{1/2}$, and the rest is at most $CP(1+\log(1/\delta))$. Take $\delta=(e+\|\rho\|_{H^2})^{-2}$. This is the logarithmic estimate of Beale, Kato and Majda~\cite{BealeKatoMajda1984}.

We choose the constant in $L$ so that $L\ge1$. Along each particle the velocity gradient obeys a Riccati equation, and its eigenvalues were studied by Liu and Tadmor~\cite{LiuTadmor2002}:
\begin{equation}
  \label{eq:riccati}
  \dot N=-N^2-hN+c\nabla E .
\end{equation}

\emph{Step 2. Largest eigenvalue:} $\gamma_3\le CL^{1/2}$. By \eqref{eq:riccati} it satisfies $\dot\gamma_3\le-\gamma_3^2+|h||\gamma_3|+L$ almost everywhere, so it decreases whenever it exceeds a multiple of $L^{1/2}$, and $L$ does not decrease.

\emph{Step 3. Bounds for $J$:} $1/P\le J\le C$. The trace of \eqref{eq:riccati} gives $(\operatorname{tr}N)^{\textstyle\cdot}\le-\frac13(\operatorname{tr}N)^2+|h||\operatorname{tr}N|+c$, since $c(1-\rho)\le c$. So $\operatorname{tr}N\le C$, without a logarithm, and $\dot J=J\operatorname{tr}N$.

\emph{Step 4. Smallest eigenvalue:} $\gamma_1\ge-CL^{1/2}$. Here we look back in time. Fix a particle and a time $s$, and let $L=L(s)$, $t_1=\epsilon L^{-1/2}$ with a small constant $\epsilon$. Suppose first that $s-t_1\ge s_0$. The matrix $A(\tau)=F(s-\tau)F(s)^{-1}$ satisfies
\[
  A''=(c\nabla E)A+hA',\qquad A(0)=1,\qquad A'(0)=-N(s).
\]
This equation acts on each column separately. Let $\mathbf a_i$ be an orthonormal basis of eigenvectors of the symmetric matrix $N(s)$, with eigenvalues $\gamma_i$, and $w_i=1-t_1\gamma_i$. By step 2, $w_i\ge\frac12$ if $\epsilon$ is small. The vector $A(\tau)\mathbf a_i$ starts at $\mathbf a_i$ with the velocity $-\gamma_i\mathbf a_i$. Since $t_1^2L=\epsilon^2$ and $t_1\le\epsilon$, Gronwall's inequality gives
\[
  |A(t_1)\mathbf a_i-w_i\mathbf a_i|\le C\epsilon\,(1+t_1|\gamma_i|)\le C\epsilon\,w_i .
\]
For $\gamma_i\le0$ the last step is an equality of $1+t_1|\gamma_i|$ and $w_i$, and for $\gamma_i>0$ it uses $t_1\gamma_i\le\frac12$. \emph{The error of each column is small relative to that column.} So for small $\epsilon$
\[
  \det A(t_1)\ge\tfrac12\,w_1w_2w_3\ge\tfrac18\,w_1 .
\]
But $\det A(t_1)=J(s-t_1)/J(s)\le C$ by step 3. Hence $1-t_1\gamma_1\le C$, which is the claim. In words: if matter were being squeezed very fast now, it would have been spread out impossibly a moment ago.

If $s-t_1<s_0$, go forward from $s_0$: in the time $s-s_0<t_1$ the matrix $F(s)F(s_0)^{-1}$ changes by $O(\epsilon)$ and its derivative is at most $C+Ct_1L\le CL^{1/2}$. So $|N(s)|\le CL^{1/2}$.

\emph{Step 5.} By steps 2 and 4, $\sup|\nabla v|\le C(1+Y)^{1/2}$.

\emph{Step 6. High norms.} For smooth $f$ on $\T^3$ integration by parts gives
\begin{equation}
  \label{eq:GN}
  \int|\nabla f|^4=-\int f\operatorname{div}\bigl(|\nabla f|^2\nabla f\bigr)\le C\sup|f|\int|\nabla f|^2|\nabla^2f|,\quad\text{so}\quad \|\nabla f\|_{L^4}^2\le C\sup|f|\,\|\nabla^2f\|_{L^2}.
\end{equation}
Apply $\nabla^3$ to the first equation in \eqref{eq:euler} and $\nabla^2$ to the second. The terms in which all derivatives fall on the transported quantity are harmless after integration by parts, at the cost of $\sup|\operatorname{div}v|$. The others are, up to constants, of the forms
\[
  \nabla v\,\nabla^3v,\quad \nabla^2v\,\nabla^2v,\qquad \nabla v\,\nabla^2\rho,\quad \nabla^2v\,\nabla\rho,\quad \rho\,\nabla^3v .
\]
By \eqref{eq:GN} with $f=\nabla v$ and $f=\rho$ their norms in $L^2$ are at most $C(1+\sup|\nabla v|)\mathcal X$. The force satisfies $\|E\|_{H^3}\le C\|\rho\|_{H^2}$. Lower derivatives are treated in the same way. So $\dot{\mathcal X}\le C(1+\sup|\nabla v|)\,\mathcal X$, and with step 5
\[
  Y(s)\le Y(s_0)+C\int_{s_0}^s(1+Y)^{1/2}\dd\sigma .
\]
Hence $Y$ is bounded on $[s_0,S)$.

\emph{Step 7. Continuation.} Now $\nabla v$ is bounded, so $|x(q)-x(q')|\ge c|q-q'|$ for all $s<S$. Since $v$ is bounded in $H^3$, $\nabla v$ is bounded in $C^{1/2}$, and $\dot F=(\nabla v)(x)F$ shows that $F$ is bounded in $C^{1/2}$. So $\Psi(s)$ stays in some $U_{\kappa,R}$, with the exponent $\frac12$ in place of $\alpha$. By Lemma~\ref{lem:local} the solution continues beyond $S$ and is smooth. \qed

\section{Plane waves and voids: proof of Theorem~\ref{thm:examples} and Corollary~\ref{cor:time}}
\label{sec:examples}

\subsection{One shell}

For $e\ge0$ let $y(s,e)$ be the solution of
\begin{equation}
  \label{eq:shelleq}
  \ddot y+h\dot y=\frac c3\bigl(y-y^{-2}\bigr),\qquad y=1+\tfrac13\,e\,s+O(s^2)\quad(s\to0).
\end{equation}
It exists, is unique, and is smooth in $(s,e)$, with $\dot y\to e/3$ and $\partial_e\dot y\to\frac13$, by the scalar version of Theorem~\ref{thm:start} (Remark~\ref{rem:scalar}). For $e>0$ we have $y>1$ and $\dot y>0$ for all $s$, because the right side is positive as long as $y>1$. It is at most $cy/3$, so the solution exists for all $s>0$. For $e<0$ we use the same solution for as long as $y>0$. Put $H(s,e)=e\,\partial_ey/y$.

\begin{lemma}
\label{lem:H}
For $e>0$ the function $H(\cdot,e)$ is strictly increasing, and $H\to0$ as $s\to0$. On bounded sets $0\le H(s,e)\le Ce$.
\end{lemma}

\begin{proof}
The function $z=\partial_ey$ satisfies $z=\frac s3+O(s^2)$ and
\begin{equation}
  \label{eq:z}
  \ddot z+h\dot z=\tfrac c3(1+2y^{-3})z .
\end{equation}
So $z>0$, and the last two claims follow. For small $s$ we have $\partial_sH>0$, since $\partial_sH\to e/3$. Suppose that $\partial_sH$ vanishes, for the first time at $s=s_1$. Let $\nu=1/H(s_1,e)$ and $g=y(1-\nu H)=y-\nu ez$. Then $g>0$ for $s<s_1$, and $g=\dot g=0$ at $s_1$. But \eqref{eq:shelleq} and \eqref{eq:z} give
\begin{equation}
  \label{eq:gap}
  \ddot g+h\dot g=\tfrac c3(1+2y^{-3})g-c\,y^{-2},
\end{equation}
so $\ddot g(s_1)<0$, and $g<0$ shortly before $s_1$. This is a contradiction.
\end{proof}

In words: $g$ is the gap between neighbouring shells, and gravity pulls them together. So the gap cannot just touch zero and open again.

\subsection{The exact solutions}

\begin{lemma}
\label{lem:exact}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
  \item For a family of separate balanced voids let
  \[
    x(q,s)=c_i+y\bigl(s,e_i(|q-c_i|)\bigr)\,(q-c_i)\ \text{ in }B_i,\qquad x(q,s)=q\ \text{ outside}.
  \]
  This map is smooth for all $s>0$. At a label with $|q-c_i|=R>0$ the matrix $F$ has, in the radial and the two other directions, the eigenvalues $g,y,y$ with
  \begin{equation}
    \label{eq:g}
    g=y\,\bigl(1-\nu_i(R)\,H(s,e_i(R))\bigr),\qquad \nu_i=-R\,e_i'/e_i .
  \end{equation}
  As long as $J>0$ everywhere, $x$ is the growing mode of \eqref{eq:voids}.
  \item For a plane wave the growing mode is $x=q-D(s)\,(p(q_1),0,0)$, as long as $J=1-D(s)\,p'(q_1)>0$. Here $\ddot D+h\dot D=cD$, $D=s+O(s^2)$, and $\dot D>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each component of $\psi_1$ is a smooth function that vanishes where the same component of $q-c_i$ does, so it may be divided by it, and $e_i(|q-c_i|)$ is a smooth function of $q$. Since $\psi_1$ is smooth and vanishes outside the balls, all derivatives of $e_i$ vanish at the edge $R=R_i$. Also $y$ is smooth in $e$ up to $e=0$. The eigenvalues are $\partial_R(Ry)$, $y$, $y$. Let $J>0$ everywhere until some time. Until then the shells keep their order. The sphere of radius $R_i$ does not move, since $y(s,0)=1$. Let $r$ be the radius of the shell $R$. The sphere of radius $r$ about $c_i$ contains the mass $\frac{4\pi}3R^3$. By Gauss's theorem the field
\[
  E(x)=\frac13\Bigl(1-\frac{R^3}{r^3}\Bigr)(x-c_i)\ \text{ in }B_i,\qquad E=0\ \text{ outside},
\]
satisfies \eqref{eq:divcurl}, and it is the gradient of a periodic function. So it is the force, also for many voids together: \emph{a balanced void is not felt outside.} With $r=Ry$ the equation of motion is \eqref{eq:shelleq}. Since $\Psi=s\psi_1+O(s^2)$, the uniqueness in Theorem~\ref{thm:start} shows that this is the growing mode.

(b) For $x_1=q_1+\Psi_1(q_1)$, increasing in $q_1$ and with $\int\Psi_1\dd q_1=0$, the field is $E_1=x_1-q_1=\Psi_1$: its derivative in $x_1$ is $1-\rho$, and its mean over $x_1$ is $\int\Psi_1(1+\Psi_1')\dd q_1=0$. So \eqref{eq:ode} reads $\ddot\Psi_1+h\dot\Psi_1=c\Psi_1$.
\end{proof}

\subsection{The first crossing}

\emph{Voids.} For $0<R<R_i$ let $s_i(R)$ be the time at which $\nu_i(R)H(s,e_i(R))=1$, and $s_i(R)=\infty$ if there is none. By Lemma~\ref{lem:H} it is unique, and $g>0$ before. For every finite $S$ the set $\{s_i\le S\}=\{\nu_i\,H(S,e_i)\ge1\}$ is a \emph{compact} subset of $(0,R_i)$, because $\nu_iH(S,e_i)\le CR|e_i'(R)|$ tends to $0$ at $R=0$ and at $R=R_i$. So if one shell crosses in finite time, then
\begin{equation}
  \label{eq:Tc}
  T_c=\min_i\min_Rs_i(R)
\end{equation}
is attained, it is the first time with $\min J=0$, and the labels with $J(\cdot,T_c)=0$ are exactly the shells with $s_i(R)=T_c$. None of them is a centre.

\emph{Without dark energy every void crosses.} There \eqref{eq:shelleq} does not change if $(s,e)$ is replaced by $(as,e/a)$ with $a>0$. So $y$ and $H$ depend on $w=se$ only. In physical coordinates \eqref{eq:shelleq} is Newton's equation for a shell with positive energy, with the solution
\[
  y=\Bigl(\frac29\Bigr)^{1/3}\frac{\cosh\theta-1}{(\sinh\theta-\theta)^{2/3}},\qquad w=\frac3{20}\bigl(6(\sinh\theta-\theta)\bigr)^{2/3},
\]
where $y=1+\theta^2/20+\dots$ and $w=3\theta^2/20+\dots$ for small $\theta$. Differentiation gives $H=\dd\ln y/\dd\ln w$ as in Corollary~\ref{cor:time}. It tends to $0$ for $\theta\to0$ and to $\frac12$ for $\theta\to\infty$, and it increases by Lemma~\ref{lem:H}. So the shell $R$ crosses if and only if $\nu_i(R)>2$, at the time $H^{-1}(1/\nu_i(R))/e_i(R)$. For two neighbouring shells this condition is known: it is equation~(2.5) of Blumenthal and others~\cite{BlumenthalEtAl1992}. Shells with $\nu_i>2$ exist in every void: if $\nu_i\le2$ near $R_i$, then $e_i\ge cR^{-2}$ there, which contradicts $e_i(R_i)=0$. With \eqref{eq:Tc} this proves Corollary~\ref{cor:time}. \qed

\emph{Plane waves.} The first crossing is at $D(T_c)\max p'=1$, if $D$ reaches this value, and $J=0$ on the planes where $p'$ is largest.

\subsection{Proof of Theorem~\ref{thm:examples}}

Let $\bar x$ be one of the exact solutions, with finite $T_c$. As a map it is smooth also at and after $T_c$. We choose the constants of Theorem~\ref{thm:sheet} in the order in which they depend on each other.

\emph{Step 1, $M$, $b$, $\ell_0$, $v_0$.} Where $\bar J(\cdot,T_c)=0$, the two other singular values of $F$ are $y\ge1$ for voids and $1$ for plane waves. Moreover $\partial_s\bar J<0$ there: for voids $\dot g=-y\,\nu_i\,\partial_sH<0$ by Lemma~\ref{lem:H}, for plane waves $-\dot D\,p'<0$. By continuity and compactness there are $M,\ell_0,v_0,\delta>0$ such that on $[T_c-\delta,T_c]$ the sum in (H1) is at most $M/2$, and where $\bar J\le2\ell_0$ the product of the two largest singular values is at least $\frac34$ and $\partial_s\bar J\le-2v_0$. Let $b=\frac12$.

\emph{Step 2, $r_0$ and $d_0$.} Now $r_0$ is fixed by Section~\ref{sec:charts}. The map $\bar x(\cdot,T_c)$ is \emph{one to one}: $\partial_R(Ry)\ge0$, and since $\bar x$ is generic the zeros contain no interval, so $Ry$ is strictly increasing. The same holds for $q_1-D(T_c)p(q_1)$. By compactness there is $d_0>0$ such that $|\bar x(q,s)-\bar x(q',s)|\ge2d_0$ for $|q-q'|\ge r_0$ and $T_c-\delta\le s\le T_c$, after making $\delta$ smaller.

\emph{Step 3, $k_0$ and $T_1$.} Theorem~\ref{thm:sheet} gives a $k_0$ that serves for every $T_1\in[T_c-\delta,T_c)$. Since $\min\bar J(\cdot,s)\to0$ as $s\to T_c$, we can choose $T_1$ with $0<\min\bar J(\cdot,T_1)\le\frac12k_0v_0$.

\emph{Step 4, neighbours.} By Theorem~\ref{thm:start} and Lemma~\ref{lem:local}(a) the state at $T_1$ depends continuously, in $C^{1,\alpha}$, on the initial field in $C^{1,\alpha}$. So for $\|\tilde\psi_1-\psi_1\|_{C^{1,\alpha}}<\varepsilon$ the growing mode of $\tilde\psi_1$ exists up to $T_1$ with $J>0$, satisfies (H1) to (H4) with the constants $M,b,\ell_0,v_0,d_0$, and $\min J(\cdot,T_1)\le k_0v_0$. \qed

\subsection{The excluded profiles}

\begin{proposition}
\label{prop:generic}
Fix the balls $B_1,\dots,B_N$. Among the smooth profiles $(e_1,\dots,e_N)$ for which at least one shell crosses, those for which $\min s_i$ is attained by exactly one shell $R_*$ of one void, with $s_i''(R_*)>0$, form, within these profiles, a set that is open in $C^3$ and dense in every $C^k$. The same holds for plane waves and the maximum of $p'$. So the profiles that are not generic are contained in a closed set without interior.
\end{proposition}

\begin{proof}
\emph{Plane waves.} Openness is clear. For density let $p'$ be largest at $q_*$ and add $\frac{\epsilon}{2\pi}\sin(2\pi(q_1-q_*))$ to $p$. Then $p'$ has its only maximum at $q_*$, with a negative second derivative.

\emph{Voids, open.} Near $R=0$ and $R=R_i$ the bound $\nu_iH\le CR|e_i'|$ holds uniformly for nearby profiles, so no shell there crosses before $T_c+1$. In between, $\nu_iH(s,e_i)$ depends continuously on the profile, in $C^2$ if the profile varies in $C^3$, and $\partial_sH>0$. So $s_i$ changes little in $C^2$ near $R_*$ and stays above its minimum elsewhere.

\emph{Voids, dense.} The equation $\nu_iH(s_i,e_i)=1$ can be read backwards: \emph{the crossing times determine the profile.} Given a positive function $\tau(R)$, a profile with $s_i=\tau$ is a solution of
\begin{equation}
  \label{eq:inverse}
  e'=-\frac{e}{R\,H(\tau(R),e)} .
\end{equation}
Let $T_c$ be the first crossing for the given profiles and $Z_i=\{s_i=T_c\}$, compact subsets of $(0,R_i)$. Cover them by finitely many intervals with disjoint closures, and with $s_i$ finite on these closures. Choose a shell $R_*$ in one of the $Z_i$. On the interval that contains $R_*$ solve \eqref{eq:inverse} with $\tau=s_i+\epsilon(R-R_*)^2$, on the others with $\tau=s_i+\epsilon$, starting at the left end with the old value of $e_i$. The solutions differ from $e_i$ by $O(\epsilon)$ in every $C^k$. Multiply the difference by a cutoff that is $1$ near $Z_i$ and $0$ near the ends of the interval. Where the cutoff is $1$ the new crossing times are $\tau$. Elsewhere the old ones exceed $T_c$ by a fixed amount, and the new ones still do so for small $\epsilon$. So the new minimum is $T_c$, attained only at $R_*$, with a second derivative of at least $2\epsilon$.
\end{proof}

\subsection{Every start collapses: proof of Corollary~\ref{cor:every}}
\label{sec:every}

Theorem~\ref{thm:smooth} gives a statement about \emph{all} growing modes when it is combined with a known fact. Bertschinger and Jain~\cite{BertschingerJain1994} proved that an element of matter that is denser than the mean at the start collapses at least as fast as a round ball with the same initial density and velocity divergence. For a background that does not expand, Cheng and Tadmor~\cite{ChengTadmor2009} used the same inequality, and Chae and Tadmor~\cite{ChaeTadmor2008} a weaker one without the density. We include the short proof (steps 2 and 3).

\emph{Step 1, $a>0$.} The mean of $\operatorname{div}\psi_1$ is zero. If it were zero everywhere, $\psi_1$ would be the gradient of a periodic harmonic function, so $\psi_1=0$. Let $-\operatorname{div}\psi_1=a$ at the label $q_0$.

\emph{Step 2, an inequality.} Follow the particle $q_0$ and put $\vartheta=\operatorname{tr}N=\dot J/J$ and $Y=J^{1/3}$. Since $N$ is symmetric, $\operatorname{tr}N^2\ge\vartheta^2/3$, and the trace of \eqref{eq:riccati} gives $\dot\vartheta\le-\vartheta^2/3-h\vartheta+c(1-1/J)$. With $\dot Y=Y\vartheta/3$ the squares cancel:
\[
  \ddot Y+h\dot Y\le\tfrac c3\bigl(Y-Y^{-2}\bigr),\qquad Y=1-\tfrac13as+O(s^2),\quad\dot Y\to-\tfrac13a .
\]
This is the shell equation \eqref{eq:shelleq} for $e=-a$, a round ball with the density contrast $a$, as an inequality.

\emph{Step 3, comparison.} Let $0<a'<a$, let $\bar y=y(s,-a')$ solve \eqref{eq:shelleq}, and $u=Y-\bar y$. Then $u\to0$ and $\dot u\to-\frac13(a-a')<0$ as $s\to0$. As long as $\dot u<0$ we have $u<0$, and since $y-y^{-2}$ increases with $y>0$, $\ddot u+h\dot u<0$. So $\dot u\exp(\int h)$ decreases and $\dot u$ cannot return to zero. Hence $Y<\bar y$ for as long as both are positive, and $J>0$ cannot last beyond the time at which $\bar y$ reaches zero. The time at which $\bar y$ reaches zero is continuous in $a'$, because $\bar y$ falls there at a rate that is bounded away from zero. Let $a'\to a$.

\emph{Step 4, the time.} Without dark energy $y(s,-a)$ is given by the formulas in the proof of Corollary~\ref{cor:time} with $\cosh\theta-1$ and $\sinh\theta-\theta$ replaced by $1-\cos\theta$ and $\theta-\sin\theta$, and with $w=as$. It reaches zero at $\theta=2\pi$. By Theorem~\ref{thm:smooth} the density is unbounded at the end of the interval on which the solution is smooth with $J>0$. \qed

With dark energy the same proof works if $y(s,-a)$ reaches zero, with this time as the bound.

For a plane wave $D_*=1/a$. The bound says when, not how: which of the directions is crushed is the question of Theorem~\ref{thm:sheet}.

\begin{remark}[Round balls that collapse to a point]
\label{rem:round}
Not every start forms a sheet first. Take one ball in \eqref{eq:voids} with $e=-\beta$, where $\beta>0$ inside the ball, $\beta=0$ at the edge, and $\beta'<0$ between the centre and the edge, for example $\beta(R)=\exp(1-1/(1-R^2))$ in units of the radius. This is a round ball whose mean contrast falls outward, balanced by the matter around it. As in Lemma~\ref{lem:exact}(a) the growing mode is $x=c_1+y(s,-\beta(R))\,(q-c_1)$ for as long as $J>0$. Its two sideways eigenvalues are $y$, and the radial one is
\[
  \partial_R(Ry)=y+R\,e'\,\partial_ey\ \ge\ y ,
\]
because $e'=-\beta'\ge0$ and $\partial_ey>0$ by \eqref{eq:z}. So no shells cross while $y>0$. By step 4 above $y(s,-\beta(R))$ reaches zero at $s=1.686\dots/\beta(R)$, without dark energy, and this is earliest at the centre, where $\beta$ has its only maximum. There $F=y\mathbf 1$, so all three directions close at the same moment, $F$ has rank zero, and matter is crushed to a \emph{point}. The bound \eqref{eq:every} is attained. Of course (H2) fails here. So a statement that the first collapse is a sheet can hold at most for generic starts.
\end{remark}

\section{The start: proof of Theorem~\ref{thm:start}}
\label{sec:proofstart}

That solutions exist near the start is known: Zheligovsky and Frisch~\cite{ZheligovskyFrisch2014} constructed them as convergent series in time without dark energy, and Rampf, Villone and Frisch~\cite{RampfVilloneFrisch2015} with it. We also need that the solution is the only one with $\Psi=O(s)$, and that it depends smoothly on $\psi_1$ in $C^{1,\alpha}$. The following short proof gives all three.

With the scale factor as time $s$, and $\gamma(s)=\beta_\Lambda s^3/(1+\beta_\Lambda s^3)$, where $\beta_\Lambda\ge0$ is today's ratio of dark energy to matter,
\begin{equation}
  \label{eq:hc}
  h=\frac3{2s}(1+\gamma),\qquad c=\frac3{2s^2}(1-\gamma).
\end{equation}
For $\beta_\Lambda=0$ this is \eqref{eq:eds}. So \eqref{eq:ode} can be written as
\begin{equation}
  \label{eq:start}
  \ddot\Psi+\frac3{2s}\dot\Psi-\frac3{2s^2}\Pi\Psi=\frac{\mathcal Q}{s^2},\qquad
  \mathcal Q=\tfrac32\bigl(G[\Psi]-\Pi\Psi\bigr)-\tfrac32\gamma\,\bigl(G[\Psi]+s\dot\Psi\bigr).
\end{equation}

\emph{Step 1. The linear equation.} On the range of $\Pi$ the left side has the solutions $s$ and $s^{-3/2}$. On the range of $1-\Pi$, which feels no linear gravity, it has the solutions $1$ and $s^{-1/2}$. If $\|\mathcal Q(s)\|_{1,\alpha}\le As^2$, then
\begin{equation}
  \label{eq:greens}
  \mathcal S\mathcal Q(s)=\frac25\int_0^s\Bigl(\frac s{\sigma^2}-\frac{\sigma^{1/2}}{s^{3/2}}\Bigr)\Pi\mathcal Q(\sigma)\dd\sigma
  +2\int_0^s\Bigl(1-\frac{\sigma^{1/2}}{s^{1/2}}\Bigr)(1-\Pi)\mathcal Q(\sigma)\frac{\dd\sigma}\sigma
\end{equation}
is a solution of \eqref{eq:start} for given $\mathcal Q$, with $\|\mathcal S\mathcal Q\|_{1,\alpha}\le CAs^2$ and $\|(\mathcal S\mathcal Q)^{\textstyle\cdot}\|_{1,\alpha}\le CAs$. Here we use that $\Pi$ is bounded on $C^{1,\alpha}$, Lemma~\ref{lem:G}(b). As a test, $\mathcal Q=s^2$ in the range of $\Pi$ gives $\frac27s^2$, and $\mathcal Q=s^3$ in the range of $1-\Pi$ gives $\frac2{21}s^3$. Times $\frac32$ these are the numbers $\frac37$ and $\frac17$ of perturbation theory.

\emph{Step 2. The solution.} Let $\psi_1$ be the gradient of a periodic function. We look for a fixed point of $\Psi\mapsto s\psi_1+\mathcal S\mathcal Q[\Psi]$ in the space with the norm $\sup_{0<s\le s_*}(s^{-1}\|\Psi\|_{1,\alpha}+\|\dot\Psi\|_{1,\alpha})$. By Lemma~\ref{lem:G}, $G[\Psi]-\Pi\Psi$ is quadratic: on a ball of radius $R$ in this space
\[
  \|\mathcal Q[\Psi]-\mathcal Q[\Phi]\|_{1,\alpha}\le C(R)\,s^2\,\bigl(s^{-1}\|\Psi-\Phi\|_{1,\alpha}+\|\dot\Psi-\dot\Phi\|_{1,\alpha}\bigr),
\]
and $\mathcal Q[0]=0$. With step 1 the map is a contraction if $s_*$ is small. This gives a solution with $\Psi=s\psi_1+O(s^2)$ and $\dot\Psi\to\psi_1$.

\emph{Step 3. Uniqueness.} Let $\Psi=O(s)$ be any solution. By \eqref{eq:ode} $(s^{3/2}\dot\Psi)^{\textstyle\cdot}=O(s^{1/2})$ up to harmless factors, so $\dot\Psi=\mathbf bs^{-3/2}+O(1)$, and $\Psi=O(s)$ forces $\mathbf b=0$. So $\mathcal Q=O(s^2)$, and $\Psi-\mathcal S\mathcal Q$ solves the homogeneous equation and is $O(s)$. Hence it equals $s\psi$ with $\psi=\Pi\psi$, and $\psi=\lim\Psi/s$. So every solution that is $O(s)$ is the fixed point of step 2 for this $\psi$.

\emph{Step 4. Dependence and smoothness.} The map in step 2 is smooth in $(\Psi,\psi_1)$, because $s^{-2}(G[\Psi]-\Pi\Psi)=\int_0^1(1-\theta)\,d^2G[\theta\Psi](\Psi/s,\Psi/s)\dd\theta$. So its fixed point is a smooth function of $\psi_1$ in $C^{1,\alpha}$. Lemma~\ref{lem:local}(a) carries this on to every later time at which the solution exists. If $\psi_1$ is smooth, then the argument with shifted labels in the proof of Lemma~\ref{lem:local}(c) shows that $\Psi(\cdot,s)$ and $\dot\Psi(\cdot,s)$ are smooth for $0<s\le s_*$. By Lemma~\ref{lem:local}(c), started at any $s_0\in(0,s_*]$, the solution is then of class $C^\infty$ on $\T^3\times(0,S_*)$, where $(0,S_*)$ is its maximal interval with $J>0$.

\emph{Step 5. No rotation.} Let $w$ be the field of Lemma~\ref{lem:local}(d). As $s\to0$ it tends to $\sum_k\nabla\psi_{1,k}\times\nabla q_k=0$, because $\partial_l\psi_{1,k}$ is symmetric. From $\dot w=-hw$ we get $w(s)=w(s_1)\exp(-\int_{s_1}^sh)$. For $s_1\to0$ both factors tend to $0$. So $w=0$ for all $s$. By Lemma~\ref{lem:local}(d) $\nabla_xv$ is symmetric, so the velocity has no rotation for as long as the solution exists with $J>0$. \qed

\begin{remark}[Scalar version]
\label{rem:scalar}
Steps 1 to 4 apply word for word to the scalar equation \eqref{eq:shelleq}, with $\Psi=y-1$, with $\Pi=1$ and with $G[\Psi]=\frac13\bigl((1+\Psi)-(1+\Psi)^{-2}\bigr)=\Psi+O(\Psi^2)$. The role of $\psi_1$ is played by the number $e/3$. They also apply to the linear equation for $D$ in Lemma~\ref{lem:exact}(b).
\end{remark}

\section{Checks against known numbers}
\label{sec:checks}

The theorems do not rest on any computation. Three known numbers and two numerical tests can be compared with them.

\emph{Perturbation theory.} The construction in the proof of Theorem~\ref{thm:start} gives back the coefficients of the growing mode that perturbation theory has long used: $\tfrac37$ for the gradient part at second order, and $\tfrac17$ for the rotational part of the displacement at third order~\cite{RampfBuchert2012}.

\emph{The edge of a uniform void.} For a void of uniform density the mean deficit outside its edge falls like $R^{-3}$, so $\nu=3$ there, and the shells at the edge cross when $H(w)=\tfrac13$. Corollary~\ref{cor:time} gives $w=2.717$, the value that is known from the theory of cosmic voids~\cite{BlumenthalEtAl1992,JenningsLiHu2013}. Such a void is not balanced within a finite distance and its profile has a corner, so it lies outside Theorem~\ref{thm:examples}. It tests the formula only.

\emph{The first wall around a balanced void.} Table~\ref{tab:first} compares Corollary~\ref{cor:time} with a direct integration of Newton's law for the shells in three balanced voids. The results agree to six significant digits, also when no derivative is used and the run simply stops as soon as two shells change places. Figure~\ref{fig:void} shows the first of these voids.

\FigureVoid

\TableFirst

\emph{The force near a fold.} This is a test of the estimate \eqref{eq:force}, not a solution of the equations of motion: we prescribed two folds and computed the derivatives of their force directly as an integral over sheets, without a grid in space and without using the density (Figure~\ref{fig:force}). While the time left falls from $10^{-1}$ to $10^{-5}$, and the highest density grows from $10$ to $10^5$, the largest derivative at the points that we sampled stays between $0.86$ and $1.01$ in units of $c$ for a smooth fold with tilt and curvature. At the second fold, whose sheets are only of class $C^{1,1/2}$, it grows like $t^{-1/2}$. For small $t$ the largest of these values lies at $q_1=0$, $y=0$, where an expansion by hand gives $0.744\,t^{-1/2}+1.99\log(1/t)+O(1)$, in agreement with the computed values. So the power is approached slowly: between the last two times it is still $-0.47$. The power $-\frac12$ is the rate of the first estimate in \eqref{eq:force} for $\alpha=\frac12$, so this estimate has the right power for such sheets. At the smooth fold the force is tamer than we prove. The second estimate, for the H\"older norm, and other values of $\alpha$ were not tested.

\section{Open questions}
\label{sec:open}

\begin{question}[Generic initial states]
Without dark energy every growing mode except the uniform state collapses (Corollary~\ref{cor:every}). Not every one of them forms a sheet first: an exactly round overdense ball can collapse to a point (Remark~\ref{rem:round}). Is the first collapse a sheet for an open and dense set of growing modes? Theorem~\ref{thm:sheet} shows that a collapse that meets its hypotheses survives every small change of the initial state, so what is missing is that almost every state leads to such a collapse. Without gravity the first singularities are known for an open dense set of all velocity fields~\cite{ChenElKatriHuang2026}. Fields without rotation form a closed set without interior among these, so even there the corresponding statement for growing modes does not follow at once.
\end{question}

\begin{question}[Three crossing waves]
A standard test of perturbation theory and simulation is the growing mode that consists of three plane waves in three perpendicular directions~\cite{SagaTaruyaColombi2018}. If two of them are weak enough compared with the third, Theorem~\ref{thm:examples} applies, and the first collapse is a sheet. Does this state reach the hypotheses of Theorem~\ref{thm:sheet} also if the three strengths are different but comparable? This is a question about one explicit solution up to a time shortly before its collapse, and a computer-assisted proof seems possible.
\end{question}

\begin{question}[After the collapse]
Does the solution continue as a flow with three streams inside a thin sheet, whose two faces carry an infinite density? In one dimension the sheet of matter in phase space is known to stay smooth after the crossing~\cite{Roytvarf1994,FrischBecVillone2001}. The force near such a face depends on the position of the matter only like a square root, so the methods of this paper do not apply directly.
\end{question}

\begin{question}[The constant]
How large can $k_0$ in Theorem~\ref{thm:sheet} be taken? A useful explicit value would turn the theorem into a test that can be applied to a computed state.
\end{question}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under the author's supervision and steering, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}